\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{amscd,tikz}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Changes of coefficients and obstructions to Poincaré duality in groups},
  pdfauthor={Kefeng Liu and Aifa Wang},
  pdfsubject={Group cohomology and finiteness properties},
  pdfkeywords={Poincaré duality groups, Euler characteristic, group homology, Kourovka Notebook}
}
\calclayout
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[lemma]{Example}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\tors}{\operatorname{tors}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F_p}
\newcommand{\FP}{\mathrm{FP}}
\newcommand{\FL}{\mathrm{FL}}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\calV}{\mathcal V}
\newcommand{\Pruf}{\Z[1/p]/\Z}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\DOI}[2]{\href{https://doi.org/#1}{#2}}

\begin{document}

\title[Change of coefficients and Poincar\'e duality]
  {Changes of coefficients and obstructions to Poincar\'e duality in groups}
\author[K. Liu]{Kefeng Liu}
\address[K.~Liu]{Mathematical Sciences Research Center,\newline
  \hspace*{\parindent}Chongqing University of Technology, Chongqing 400054, China}
\email{\href{mailto:kefengliu@cqut.edu.cn}{kefengliu@cqut.edu.cn}}
\author[A. Wang]{Aifa Wang}
\address[A.~Wang]{School of Mathematical Sciences,\newline
  \hspace*{\parindent}Chongqing University of Technology, Chongqing 400054, China}
\email{\href{mailto:wangaf@cqut.edu.cn}{wangaf@cqut.edu.cn}}
\date{}
\subjclass[2020]{Primary 20J06. Secondary 20F55, 20F65, 57K40}
\keywords{Poincar\'e duality group, Euler characteristic, finiteness property,
right-angled Artin group, reflection group, integral cup product}

\begin{abstract}
We construct residually finite groups which satisfy orientable
Poincar\'e duality in dimension four over every field and fail
$\FP_2(\Z)$. Their Euler characteristics depend on the
characteristic of the field. This answers Problems 21.70 and
21.71 of the Kourovka Notebook. For the single-prime examples
we compute the integral homology of every finite-index subgroup.
For a prescribed finite set of primes we realize the drops in
Euler characteristic $16d_p$ for arbitrary positive integers
$d_p$. For both constructions we determine the defect of cap
product with arbitrary local coefficients. Over a nonzero
commutative ring $A$ duality holds precisely when the ideals
$p^jA$ stabilize at each prescribed prime. We classify the
integral middle pairings of the single-prime examples by their
Smith invariants and parity. Finally, suppose a group has
orientable rational Poincar\'e duality in dimension $2\le n\le5$
and Poincar\'e duality over each finite prime field, with
no prescribed dimensions or orientations. Then orientable
integral duality in dimension $n$ is equivalent to type
$\FP_{\lceil n/2\rceil}(\Z)$.
\end{abstract}

\maketitle

\section{Introduction}

In Problems 21.70 and 21.71 of the Kourovka Notebook
\cite[p.~195]{KN}, D.~Kielak asks whether orientable
Poincar\'e duality in a fixed dimension over every field
implies integral duality, and
whether a group of type $\FL$ over two fields can have
different Euler characteristics over them. We give a negative answer to
the first question and an affirmative answer to the second.

Let $A$ be a nonzero commutative ring with identity. A group $H$ is
of type $\FP(A)$ if the trivial $AH$-module $A$ admits a finite
resolution by finitely generated projectives. Requiring the
terms to be free gives type $\FL(A)$. We write $\FP_s(A)$
if there is a projective resolution with finitely generated
terms through degree $s$. Following \cite{BE,Br}, we call
$H$ an orientable $\PD_n(A)$-group if it is of type $\FP(A)$
and
\[
 H^i(H;AH)=0\quad(i\ne n),\qquad H^n(H;AH)\cong A
\]
as right $AH$-modules, with trivial action on $A$. There is
no assumption of finite presentability. For a field $k$
and a group of type $\FP(k)$ put
\[
              \chi_k(H)=\sum_i(-1)^i\dim_k H_i(H;k).
\]

\begin{theorem}\label{main}
For every prime $p$ there is a residually finite group $J=J_p$
with the following properties.
\begin{enumerate}
\item $J$ is an orientable $\PD_4(k)$-group of type $\FL(k)$
over every field $k$.
\item $H_2(J;\Z)\cong\Z[1/p]^{16}\oplus\Z^r$ for some
$r\ge0$. In particular $J$ fails $\FP_2(\Z)$.
\item $\chi_\Q(J)-\chi_k(J)$ is $16$ if $\operatorname{char} k=p$
and zero otherwise.
\end{enumerate}
\end{theorem}

Part \textup{(iii)} distinguishes the groups $J_p$ for
different primes and gives a second obstruction to integral
duality. Indeed, taking coinvariants of a finite
resolution by finitely generated projective $\Z J$-modules
gives a finite complex of finitely generated free abelian
groups. Tensoring it with any field computes group homology
over that field, so the Euler characteristic is constant.

The following group occurs as a retract of $J_p$. Its
construction already answers Problem 21.71.

\begin{theorem}\label{small}
For every prime $p$ there is a residually finite group
$G=G_p$ for which the trivial $kG$-module $k$ admits a
resolution of length two by finitely generated free modules
over every field $k$. Moreover
\[
 \chi_\Q(G)-\chi_k(G)=
 \begin{cases}
  1&\operatorname{char} k=p,\\
  0&\operatorname{char} k\ne p .
 \end{cases}
\]
\end{theorem}

\subsection*{Finite covers}
Let $[J_p:H]=h$ and $b=\dim_\Q H_2(H;\Q)$. Theorem~\ref{finiteJ}
gives
\[
 H_2(H;\Z)\cong
 \Z[1/p]^{16h}\oplus\Z^{b-16h}\oplus\tors H_1(H;\Z).
\]
No normality hypothesis is needed. The key step is the
calculation for subgroups of $G_p$. A power of the translation
of a mapping telescope acts unipotently on the kernel of
the map $q$ in \eqref{heighttransfer} and by a nontrivial
rational scalar on its image.

In Theorem~\ref{jumps} we prescribe the drops $16d_p$ at a
finite set of primes. We take a free product of the groups
$G_p$ and perform a single reflection construction. Classes of
square one separate the localizations in the integral homology
of the resulting group $J$. For an arbitrary finite-index
subgroup of $J$, \eqref{edgesall} gives the extension in degree
two and identifies its torsion. Proposition~\ref{evensign}
gives a sign restriction for Euler characteristics in even
dimensions.

\subsection*{Coefficients}
For a finite-index subgroup $H$ in either construction, the
following conditions are equivalent by Theorem~\ref{groupcoh}.
\[
\begin{gathered}
 H\text{ is an orientable }\PD_4(A)\text{-group}
 \quad\Longleftrightarrow\quad H^3(H;AH)=0\\
 \Longleftrightarrow\quad
 \text{for each prescribed }p,\quad p^jA=p^{j+1}A
                       \text{ for some }j\ge1 .
\end{gathered}
\]
Thus $J_p$ has duality over every $\Z/p^j\Z$, but fails
duality over the $p$-adic integers. For non-Noetherian $A$
one must also consider $\Tor_1^\Z(H_1(H;\Z),A)$ to decide
whether $H_2(H;A)$ is finitely generated
(Corollary~\ref{fgcover}). Proposition~\ref{localcap} and
Corollary~\ref{localcriterion} compute the obstruction to cap
product for an arbitrary $\Z H$-module and characterize its
vanishing.

\subsection*{Cup products and torsion}
A double mapping cylinder gives a model for $BH$
(Proposition~\ref{ringmodel}). For $J_p$ the integral cup
product in degree two depends on a local self-intersection and
its divisibility. Its Smith invariants and parity determine
its isometry class (Theorem~\ref{discriminant} and
Proposition~\ref{cupisometry}). For every positive integer $N$ prime to $p$
we obtain $2\tau(N)$ pairwise nonisomorphic groups with the
same integral homology and absolute discriminant $N^{48}$,
where $\tau(N)$ counts the positive divisors of $N$.

The chamber calculation also allows us to prescribe the
torsion in finite covers. For any finite list of finite
abelian groups, Theorem~\ref{torsionlist} gives a group $J$
with the prescribed jumps and distinct index-two subgroups
realizing the list in both first and second homology.
Their rational Betti numbers agree.

\subsection*{Integral duality}
Under orientable duality of fixed dimension $n\ge2$ over
all fields, integral duality is equivalent to type
$\FP_{\lceil n/2\rceil}(\Z)$ by
\cite[Theorem~D\textup{(i)}--\textup{(ii)}]{LW}.
That paper also gives criteria in terms of countability
and injectivity in group-ring cohomology. In
Theorem~\ref{threshold} we keep orientable rational duality
in dimension $n$ but allow the duality dimension over
$\F$ to be any $n_p\ge\lfloor n/2\rfloor$, with arbitrary
orientation character. The same finiteness condition then
forces $n_p=n$ and orientability at every prime.
For $2\le n\le5$ the lower bound on $n_p$ is automatic
(Corollary~\ref{lowdim}). In dimension four finite
presentability therefore suffices for integral duality.

\subsection*{Related results and outline}
Kropholler \cite[Theorem~1.3]{Kro} constructed groups of
type $\FP_2(k)$ over every field which fail to be of type
$\FP_2(\Z)$. The group $G$ of Theorem~\ref{small} has this
property. Moreover, $\operatorname{cd}_{\Z}G=3$ whereas
$\operatorname{cd}_kG=2$ for every field $k$
(Corollary~\ref{dimensions}). The same dimensions occur
in an example of Leary and Saadeto\u{g}lu
\cite[Example~26]{LS}. Their Bestvina--Brady group is
not finitely generated. Indeed, the defining flag complex
has infinitely many vertices, and the group maps onto the
kernel of the augmentation of the free abelian group on
these vertices. In our example the resolutions over fields
are finite free and the Euler characteristic depends on
the characteristic of the field.

A related question arises in virtual fibring. Let $H$ be a
residually finite rationally solvable group which is an
orientable $\PD_n(\Z)$-group, $n>0$. Fisher, Italiano and
Kielak \cite[Theorem~B]{FIK} give a criterion for the
existence of an epimorphism from a finite-index subgroup of
$H$ onto $\Z$ whose kernel is an orientable
$\PD_{n-1}(k)$-group over every field $k$. In discussing
the passage to integral finiteness, Kielak \cite[\S4.1]{Kie}
also recalls an earlier example of Bieri and Strebel based
on a group of Abels. Theorem~\ref{main} shows that duality
over all fields alone does not imply integral duality. It
does not settle the virtual fibring conjecture
\cite[Conjecture~4.3]{Kie}.

The proof starts with the two-sided mapping telescope of the
degree $p$ covering of a circle. Its first homology is
$S=\Z[1/p]$. A chain map associated to a right-angled Artin
group gives a two-dimensional complex $Z$ with a free
cocompact $G$-action and reduced integral homology concentrated
in degree one, where it is $\Z G\otimes_\Z S$. Attaching one
orbit of two-cells replaces $S$ by $S/\Z$. The first
complex gives the resolution of Theorem~\ref{small} in characteristic $p$ and the second
gives it in all other characteristics.

To prove Theorem~\ref{main}, we thicken the quotient of
the second complex to a four-manifold and use the reflection
group construction of Davis \cite{Davis} in the form given
by Leary \cite[\S18]{Le}. Fowler \cite[\S2]{Fow} combined
Bestvina--Brady theory with an acyclic reflection construction
for rational duality groups. In the proof of Leary's
Theorem~18.1 the covers used to fill the vertex links are
integrally acyclic. Here each filling has nonzero second
homology in characteristic $p$. We choose the framed
attaching link so that the
equivariant intersection form on this homology is given
by a nonzero scalar. The resulting chain projection splits off the middle
homology of the filled manifold. The dual of this summand
accounts for all the middle cohomology with compact supports.
The sixteen copies of $\Z[1/p]$ in Theorem~\ref{main}
arise from the sixteen vertex orbits. The same multiplicity
occurs in the cokernel of the integral cap product in
degree two (Corollary~\ref{cap}).

We use left modules for chains and right modules for their
duals. We pass from one side to the other by the involution
$\overline g=g^{-1}$ of the group ring. Chains have finite
support. On a locally finite complex we write $H_c^*$ for
cohomology with compact supports.

\section{A group with two different Euler characteristics}
\label{chainsection}

Fix a prime $p$ and put $S=\Z[1/p]$. We construct a connected two-dimensional
complex $Z$ with a free cellular action of an infinite group
$G$ such that $Z/G$ is finite and
\begin{equation}\label{initial}
             H_1(Z;\Z)\cong\Z G\otimes_\Z S,\qquad
             H_2(Z;\Z)=0.
\end{equation}
The action in the tensor product is on the first factor.
We keep track of the augmentation in order to obtain a
connected graph.

\subsection{The telescope}
Let $L$ be the two-sided mapping telescope of the degree $p$
covering of the circle. Its circles are indexed by the integers,
and the cylinder from level $j$ to level $j+1$ uses the covering
map at its upper end. Let $t$ translate the indices by one.
Take an invariant locally finite triangulation $L_0$ with
finite quotient, for instance by lifting a triangulation of
the compact PL mapping torus. Give $L$ the flag triangulation
$\operatorname{sd} L_0$. Every finite consecutive
telescope retracts to its last circle. Adding a cylinder there
induces multiplication by $p$ in degree one. Consequently
\begin{equation}\label{telescope}
    \widetilde H_i(L;\Z)=
       \begin{cases}S&i=1,\\0&i\ne1.\end{cases}
\end{equation}
We identify the first homology with $S$ by sending
the positively oriented circle at level $j$ to $p^{-j}$. Let $f_i$ count the orbits of
$i$-simplices under $T=\langle t\rangle$.

Let $A_L$ be the right-angled Artin group on the vertices of
$L$. Two generators commute when joined by an edge. Form
\[
 \Gamma=A_L\rtimes T,\qquad
 \eta:\Gamma\to\Z,\quad \eta(t)=\eta(v)=1
                       \quad(v\in L^{(0)}),\qquad G=\ker\eta .
\]
The action of $t$ permutes the vertex generators by translation
on $L$. If $\alpha:A_L\to\Z$ takes the value one on these
generators, the element $a t^{-\alpha(a)}$ is the unique
element of $G$ in the coset $aT$. Thus $G$ acts simply
transitively on $\Gamma/T$. It is infinite, since $vt^{-1}$
maps to $1$ under the extension of $\alpha$ with value zero
on $t$. Write $R=\Z G$ and $\Lambda=\Z\Gamma$.

\subsection{Two chain complexes}
Let $C$ be the cellular chain complex of the universal cover
of the Salvetti complex of $A_L$, with the induced action of
$\Gamma$. The vertices are $\Gamma/T$. A positive $i$-cube
based at the identity corresponds to an $(i-1)$-simplex
$\sigma=[v_1,\ldots,v_i]$ of $L$, since $L$ is flag. This
complex is acyclic in positive degrees. Indeed its cubical
space is the directed union of the contractible universal
covers on finite full subgraphs. The finite case follows from
the flag link criterion for the Salvetti complex
\cite{BH,Charney}. Full subgraph groups embed by the retraction
killing all other vertices, so every finite chain is contained
in such a subcomplex.

We have $C_0=\Z[\Gamma/T]$ and $C_i$ is free over $\Lambda$
of rank $f_{i-1}$ for $1\le i\le3$. Indeed a positive cube
has a distinguished initial vertex, whose stabilizer acts
freely on the nonempty simplices of the positive link,
which is a copy of $L$. Choose orientations on
orbit representatives and translate them. Writing the
generators as $e_\sigma$, with the usual sign under
reordering, the boundary is
\begin{equation}\label{cubical}
 d_C e_\sigma=\sum_{j=1}^i(-1)^{j-1}(v_j-1)
                      e_{\sigma\setminus v_j},
 \qquad e_\varnothing=[T].
\end{equation}
Here $e_{t\sigma}=t e_\sigma$. The formula follows by taking
the terminal face minus the initial face in each direction.

Define $D_0=C_0$ and
\[
 D_i=\Lambda\otimes_{\Z T} C_{i-1}(L;\Z)\qquad(1\le i\le3),
\]
with the ordinary simplicial differential, including the
augmentation into $\Lambda\otimes_{\Z T}\Z=C_0$.
Use $u_\sigma$ for $1\otimes\sigma$. Thus $d_D$ has the
formula \eqref{cubical} without the factors $v_j-1$.
Let $F:C\to D$ be the identity in degree zero and set
\[
              F(e_\sigma)=Q_\sigma u_\sigma,\qquad
              Q_\sigma=\prod_{v\in\sigma}(v-1).
\]
The factors commute on a simplex. Also
$Q_{t\sigma}=tQ_\sigma t^{-1}$. These identities verify
equivariance. In the boundary of $F(e_\sigma)$ the coefficient
of $u_{\sigma\setminus v_j}$ is
$(-1)^{j-1}(v_j-1)Q_{\sigma\setminus v_j}$. Thus $d_D F=F d_C$,
where the empty product is one in degree zero.

\begin{lemma}\label{quotient}
The map $F$ is injective. Its cokernel $W$ has $W_0=0$,
and $W_i$ is free of rank $i f_{i-1}$ over $R$ for $1\le i\le3$.
As $R$-modules, with trivial action on $\Z$, we have
\[
      H_3(W)=0,\qquad H_2(W)\cong R\otimes_\Z S,\qquad
      H_1(W)\cong\Z .
\]
\end{lemma}

\begin{proof}
On the summand belonging to $\sigma$ the map is right
multiplication by $Q_\sigma$ on $\Lambda$. Every element
of $\Lambda$ has a unique expression $\sum_n a_n t^n$
with $a_n\in R$ and finite support. The lowest and highest
degrees of $Q_\sigma$ are zero and $i$ and both coefficients
are units of $R$. In fact they are $(-1)^i$ and
$v_1\cdots v_i t^{-i}$. Right multiplication thus preserves
the lowest degree of a nonzero element and raises its highest
degree by $i$. Conjugation by $t$ preserves units, so this
argument applies in the skew Laurent ring without any domain
assumption on $R$.

The quotient $\Lambda/\Lambda Q_\sigma$ has left $R$-basis
$1,t,\ldots,t^{i-1}$. Cancel negative degrees from the
bottom using the constant coefficient, then degrees at least
$i$ from the top using the leading coefficient. The degree
calculation proves uniqueness. This gives the asserted ranks.

Since $\Lambda$ is free as a right $\Z T$-module,
\eqref{telescope} gives $H_i(D)=0$ for $i\ne2$, and
$H_2(D)=\Lambda\otimes_{\Z T} H_1(L;\Z)$. On restriction to
$G$, multiplication identifies $\Lambda$ with
$R\otimes_\Z\Z T$ as an $(R,\Z T)$-bimodule. The resulting
$H_2(D)$ is therefore $R\otimes_\Z S$, regardless of the
action of $t$ on $S$. The homology sequence of
$0\to C\to D\to W\to0$ proves the assertions. In particular
$H_1(W)\to H_0(C)$ is induced by taking the boundary in
$D$ and then the class in $H_0(C)$.
\end{proof}

\subsection{Realizing the quotient by a graph}
For a vertex $v$ let $P_v$ denote the class of $u_{[v]}$
in $W_1$. We have
\[
             vP_v=P_v,\qquad P_{t\cdot v}=tP_v ,
\]
where $t\cdot v$ denotes translation on $L$. Each vertex orbit contributes the permutation module
$\Z[\Gamma/\langle v\rangle]$ generated by $P_v$. Since
$\eta(v)=1$, the action of $G$ on these cosets is free
and transitive.

For each edge orbit fix an oriented representative $[u,v]$.
Write $e$ for the class of $u_{[u,v]}$. Since $ut^{-1}\in G$,
$e,ue$ form an $R$-basis of this summand of $W_2$, with boundaries
\[
                   P_v-P_u,\qquad uP_v-P_u.
\]
These endpoints and their $G$-translates define a free
$G$-graph $\mathcal Y$ with cellular boundary $W_2\to W_1$.
We keep the edges distinct. Since $d_Du_{[v]}=[T]$, the map
$W_1\to\Z$ in Lemma~\ref{quotient} takes each vertex to one.
Thus $H_0(\mathcal Y;\Z)=\Z$ and $\mathcal Y$ is connected.

Choose the $R$-basis of $W_3$ given in Lemma~\ref{quotient}.
Its boundaries are finite integral one-cycles in $\mathcal Y$. Each
is the cellular chain of a closed edge path, since the graph
is connected. One can join separate circuits to a common
basepoint and traverse each joining path in both directions.
Attach a two-cell for each chosen path and all its translates.
The resulting complex $Z$ is free and cocompact over $G$.
Its cellular complex is $W_3\to W_2\to W_1$, with $W_1$
in degree zero. This proves \eqref{initial}.

\begin{proposition}\label{extra}
There is a connected regular $G$-cover $X_0$ of a finite
two-complex with
\begin{equation}\label{hom}
 H_1(X_0;\Z)\cong R\otimes_\Z(\Pruf),\qquad H_2(X_0;\Z)=0.
\end{equation}
For every field $k$, $H_1(X_0;k)=0$. The module
$E_k=H_2(X_0;k)$ vanishes unless $\operatorname{char}k=p$,
when it is free over $kG$ on a generator whose coordinate
at a distinguished two-cell is $1$. The resolutions and
Euler characteristics are as in Theorem~\ref{small}.
\end{proposition}

\begin{proof}
Choose a simplicial one-cycle $\gamma$ in $L$ homologous to
the oriented circle at level zero. The image of
$1\otimes\gamma\in D_2$ in $W_2$ represents $1\otimes1$
under \eqref{initial}. As above, realize this cycle by a
closed edge path in $Z$.
Attach two-cells along this path and its $G$-translates to
obtain $X_0$. The relative group $H_2(X_0,Z;\Z)$ is free of rank one over $R$,
and the boundary sends $r$ to $r\otimes1$ in $R\otimes_\Z S$.
This map is injective, proving \eqref{hom}.
The actions give regular covers of finite complexes. Indeed
the graph is locally finite, and the finitely many attaching
paths have finite length, so only finitely many translates
meet each vertex. We may collapse the lifts of a spanning
tree of the quotient graph to put both complexes in
one-vertex presentation form in the quotient. In particular
$G$ is the deck group of $X_0\to X_0/G$. We need only the
resulting surjection $\pi_1(X_0/G)\to G$.

Suppose $\operatorname{char}k=p$. Multiplication by $p$
is invertible on $S$ and $S$ is torsion-free. Thus
$S\otimes_\Z k=\operatorname{Tor}^{\Z}_1(S,k)=0$.
By \eqref{initial} and universal coefficients, $Z$ is
$k$-acyclic. Hence projection onto the last two-cell
coordinate identifies $E_k$ with $kG$. A basis element is
obtained by subtracting from that cell the unique two-chain
in $Z$ over $k$ with the same boundary.
If $\operatorname{char}k\ne p$, the group $S/\Z$ is
$p$-primary torsion and $p$ is invertible in $k$. Both its
tensor product and its first $\operatorname{Tor}$ with $k$
vanish. Thus $X_0$ is $k$-acyclic by \eqref{hom}.
The augmented cellular chains of $Z$ and $X_0$ give free
resolutions in the two cases, with finitely many generators
in each degree. Taking coinvariants and counting cells gives
\begin{equation}\label{Gchi}
 \chi_k(G)=
 \begin{cases}
 \chi(Z/G)&\operatorname{char} k=p,\\
 \chi(Z/G)+1&\operatorname{char} k\ne p.
 \end{cases}
\end{equation}
\end{proof}

\begin{corollary}\label{nonfp}
As abelian groups,
\[
 H_1(G;\Z)\cong\Z^{f_0+1},\qquad H_2(G;\Z)\cong S\oplus\Z^{f_2}.
\]
In particular $G$ is not of type $\FP_2(\Z)$.
\end{corollary}

\begin{proof}
The complex $C$ restricted to $G$ is a free resolution,
possibly of infinite rank. In positive degrees its coinvariants
are $C_{i-1}(L;\Z)$ by the identification $G\backslash\Gamma=T$.
The first differential is zero, and \eqref{cubical} gives
$(t-1)d_L$ in degrees $i\ge2$, since every vertex generator
has image $t$ in $\Gamma/G$. Compare the differential
$(1-z)\otimes d_L$ for the infinite cyclic cover in
\cite[Proposition~6 and Corollary~7]{LS}. There $z$ acts on
the Laurent polynomial factor. Here $t$ translates $L$.

Put $Z_1=\ker d_{L,1}$ and
$B_1=\im d_{L,2}$. Multiplication by $t-1$ on finite simplicial
chains is injective. In particular $H_3(G;\Z)=0$, since
$d_{L,2}$ is injective by \eqref{telescope} and $\dim L=2$.
In degree two we obtain
\[
 H_2(G;\Z)= Z_1/(t-1)B_1,\qquad
 0\to Z_1/B_1\xrightarrow{\,t-1\,} H_2(G;\Z)
      \longrightarrow Z_1/(t-1)Z_1\to0 .
\]
The left term is $S$. Since $L$ is connected,
$\im d_{L,1}$ is the kernel of the augmentation
$(\Z T)^{f_0}\to\Z$. It is free over $\Z T$ of rank $f_0$,
using the principal augmentation ideal $(t-1)\Z T$.
Writing $I=\im d_{L,1}$, we also obtain
\[
        0\to I/(t-1)I\to H_1(G;\Z)\to\Z\to0 .
\]
Since $I/(t-1)I\cong\Z^{f_0}$, this gives the assertion in
degree one. Splitting the surjection $C_1(L;\Z)\to I$ yields
$Z_1\oplus(\Z T)^{f_0}\cong(\Z T)^{f_1}$. Taking
$T$-coinvariants shows that $Z_1/(t-1)Z_1$ is free abelian
of rank $f_1-f_0=f_2$, the last equality following from the
Euler characteristic zero of the mapping torus. This proves
the splitting. If $G$ were of type $\FP_2(\Z)$, taking
coinvariants of a resolution finite through degree two would
give finitely generated second homology, a contradiction.
\end{proof}

One can also read off the change in Euler characteristic
from Corollary~\ref{nonfp}. Both $H_1(G;\Z)$ and $H_2(G;\Z)$
are torsion-free. Since $S\otimes_\Z k$ is zero in characteristic
$p$ and is $k$ otherwise, universal coefficients give
\[
  \dim_k H_1(G;k)=f_0+1,\qquad
  \dim_k H_2(G;k)=
  \begin{cases}
    f_2&\operatorname{char} k=p,\\
    f_2+1&\operatorname{char} k\ne p .
  \end{cases}
\]
The higher homology groups vanish since $H_i(G;\Z)=0$ for
$i\ge3$ and $H_2(G;\Z)$ is torsion-free.

\begin{corollary}\label{dimensions}
For every field $k$ we have
\[
       \operatorname{cd}_{\Z}G=3,\qquad
       \operatorname{cd}_kG=2 .
\]
\end{corollary}

\begin{proof}
The augmented complex $C$ restricted to $G$ is a free
$\Z G$-resolution of length three. If
$\operatorname{cd}_{\Z}G\le2$, take a projective resolution
of length at most two and pass to coinvariants. The term in
degree two is a direct summand of a free abelian group.
Its subgroup $H_2(G;\Z)$ is therefore free abelian. This
contradicts Corollary~\ref{nonfp}, since $1\in\Z[1/p]$ is
divisible by every power of $p$.

Proposition~\ref{extra} gives $\operatorname{cd}_k G\le2$.
The vertices of any triangle of $L$ generate a copy of
$\Z^3$ in $A_L$ on which $\eta$ is the sum of the
coordinates. Its intersection with $G$ is isomorphic to
$\Z^2$. Restriction to this subgroup gives the reverse
inequality.
\end{proof}

\begin{example}\label{counts}
Lemma~\ref{quotient} and \eqref{Gchi} give
$\chi_{\F}(G)=f_0-2f_1+3f_2$ and
$\chi_{\Q}(G)=\chi_{\F}(G)+1$. Take
$p=2$ and triangulate each level circle with five vertices
numbered modulo five. In a covering cylinder use ten vertices
at the upper end before identifying it with the next circle.
Triangulate the sector from $i,i+1$ below to
$2i,2i+1,2i+2$ above by a fan from $i$ and identify upper
indices modulo five. Each lower vertex meets three distinct
upper vertices. The numbers of simplex orbits in $L_0$ are
$(5,20,15)$, hence in its barycentric subdivision they are
$(40,130,90)$. Thus $\chi_\Q(G)=51$ and
$\chi_{\mathbb F_2}(G)=50$.
\end{example}

\subsection{Residual finiteness}\label{rf}
We use the following special case of a criterion of Needham
\cite[Theorem~1.1]{Needham}. We include the short argument.

\begin{lemma}\label{separation}
Let a residually finite group $P$ act on a locally finite
graph $\mathcal G$, freely on its vertices with finitely many
vertex orbits. Let $B(\mathcal G)$ be the right-angled Artin
or right-angled Coxeter group on this graph. Then
$B(\mathcal G)\rtimes P$ is residually finite.
\end{lemma}

\begin{proof}
Consider a nonidentity element of the semidirect product.
If its $P$-component is nontrivial, it survives in a finite
quotient of $P$. Otherwise choose a finite set of vertices
supporting a word representing the element. There exists a normal subgroup
$P_0$ of finite index in $P$ whose orbit projection is
injective on this set together with all its neighbors. For
each pair of distinct vertices in the enlarged finite set,
at most one element of $P$ carries the first to the second.
Exclude these finitely many nonidentity elements. The image
of the support spans the same full subgraph in the finite
orbit graph, where loops are discarded and multiple edges
identified. Indeed an edge between the images of two
support vertices lifts to an edge from the first to a
neighbor in the orbit of the second. By injectivity this
neighbor is the second vertex. We have a homomorphism
\[
   B(\mathcal G)\rtimes P\longrightarrow
             B(P_0\backslash\mathcal G)\rtimes(P/P_0).
\]
It preserves the nontriviality of the chosen word since the
subgroup on a full subgraph embeds by a retraction. The
target is residually finite, by residual finiteness of
finite graph products of residually finite groups
\cite{Green} and passage to finite extensions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{small}]
Apply Lemma~\ref{separation} with $P=T$ on the graph of
$L$. Then $\Gamma$ and its subgroup $G$ are residually
finite. Proposition~\ref{extra} gives the required resolutions
and Euler characteristics.
\end{proof}

\section{The equivariant intersection form}\label{form}

Collapse a maximal tree as in Proposition~\ref{extra}. Let
$B$ be the oriented four-manifold obtained from a four-ball
by attaching a one-handle for each generator of the resulting
presentation of $\pi_1(X_0/G)$. The inclusion
$\partial B\to B$ induces an isomorphism of fundamental
groups. Represent the relators by disjoint oriented circles
in $\partial B$, each with a path to the basepoint. This is
possible by general position. Choose framings and attach
two-handles. The resulting compact oriented manifold $V$
is homotopy equivalent to $X_0/G$ by the handle description
\cite{GS}. We use the associated PL structures.

Pull back the cover $X_0\to X_0/G$ along this equivalence
to obtain a connected $G$-cover $X\to V$. Write $M=\partial X$
and let $\widetilde B$ be the preimage of $B$. In the dual
handle decomposition relative to $\partial V$ all indices
are at least two. Such handles cannot join components or
add generators to the fundamental group. Thus $\partial V$
is connected and $\pi_1(\partial V)\to\pi_1(V)$ is onto.
It follows that $M$ is connected.

The lifted homotopy equivalence identifies $H_2(X;k)$
with $E_k$ of Proposition~\ref{extra}. As $\widetilde B$
has the homotopy type of a graph, the natural map
\begin{equation}\label{cores}
          H_2(X;k)\longrightarrow H_2(X,\widetilde B;k)
\end{equation}
is injective. The target is free over $kG$ on the chosen
lifts of the oriented core disks. These are the two-cell
coordinates used in Proposition~\ref{extra}.

For classes represented by cycles in the interior put
\[
       \lambda_k(z,w)=\sum_{g\in G}(z\cdot g w)\,g\in kG .
\]
The dot denotes oriented intersection. The sum is finite
by properness. The form is linear in the first variable,
conjugate linear in the second and Hermitian, since the
dimension is four and the action preserves orientation.

\subsection{Changing the framed link}
Write $z$ for the generator of $H_2(X;\F)$ with last
coordinate one. We use both the equivariant form upstairs
and the ordinary integral form downstairs. Throughout the
following modifications, homology is identified by the
coordinates on the relative cores.

\begin{lemma}\label{adjust}
The framed attaching circles can be chosen so that
$\lambda_{\F}(z,z)=\theta\,1$ for any prescribed
$\theta\in\F^\times$. More precisely, the ordinary integral
intersection form on $H_2(V;\Z)$ can first be changed by
any integral symmetric bilinear form. Keeping the resulting
ordinary form fixed, one can then make $\lambda_{\F}(z,z)$
equal to its augmentation times the identity.
\end{lemma}

\begin{proof}
Index the old two-handles by $j$ and choose a lift of each
core. Let $b_j\in\Z G$ be arbitrary. The elementary
modification below changes the relative cores by
\begin{equation}\label{norms}
                       e'_j\longmapsto e_j+b_j e_u
\end{equation}
in a larger handlebody, where $e_u$ is the core of one
auxiliary handle.

In a ball in $\partial B$ disjoint from the attaching link,
add an unknot of framing $\epsilon=\pm1$ and attach its
two-handle. Denote the enlarged manifold by $V^+$ and the
corresponding cover by $X^+$. Capping the new core by a disk
in the ball gives a class $u$ in a chosen lift. We have
an orthogonal decomposition
\[
 H_2(X^+;\F)=H_2(X;\F)\oplus\F G u,\qquad
                  \lambda^+(u,u)=\epsilon .
\]
Indeed, the new attaching word is trivial. The capped cores
in distinct translates are disjoint, and the old cycles may
be taken away from the balls and new handles. Downstairs
the corresponding capped core has square $\epsilon$.

Choose a smaller copy $B_0$ of $B$ by removing an open
boundary collar. Write the auxiliary handle as $D^2\times D^2$
attached along $\partial D^2\times D^2$. For each signed
occurrence of $g$ in $b_j$, take a separate parallel disk
$D^2\times\{q\}$, with $q$ a distinct nonzero point in
$\operatorname{int}D^2$. Orient it according to the sign.
The disks are pairwise disjoint although two positively
oriented boundary push-offs have linking number $\epsilon$.

Join the boundary of each such disk to the $j$-th old
attaching circle by a band. Starting on the chosen lift
of that circle, the band assigned to $g$ must end in the
$g$-translate of the chosen ball. The surjection
$\pi_1(\partial B)\to G$ allows these choices of arcs.
By general position in the three-manifold $\partial B$,
the arcs can be taken embedded and mutually disjoint with
interiors disjoint from the link and all push-offs.
The homotopies fix the distinct endpoints, so their lifts
still end in the prescribed balls. Thicken the arcs to
disjoint oriented bands away from the marked points of
the old attaching circles.

Use the traces of these band surgeries in the collar to
join the old cores to their assigned parallel disks.
Each resulting surface is a boundary connected sum of disks,
hence a disk. Extend any unused core by a product annulus.
The disks are disjoint and meet $\partial B_0$ along their
boundaries. After rounding corners each has a trivial normal
disk bundle, since its base is contractible. Choose disjoint
tubular neighborhoods which are products in a collar of
$\partial B_0$. Together with $B_0$ these are an oriented
handlebody $V'\subset V^+$ with the original number of
two-handles and the framings induced by the disks.

Carry the marked points and basing paths to $\partial B_0$
along the collar. Each band inserts a conjugate of a
null-homotopic push-off. Under the collar retraction the
old and new loops are based homotopic. The resulting
homotopy equivalence of presentation complexes is the
identity on the identified one-skeleta and preserves the
relative two-cell coordinates and the epimorphism onto $G$.

Let $X'$ be the induced cover of $V'$ and $\widetilde B_0$
the preimage of $B_0$. The based homotopies lift from the
chosen initial points. Hence the connecting maps for
$(X',\widetilde B_0)$ and $(X,\widetilde B)$ agree on
corresponding cores under the identification of the first
homology groups of the lifted one-handlebodies. Exactness
and \eqref{cores} identify the absolute classes by their
coordinates. In the relative map
\[
 H_2(X',\widetilde B_0;\F)\longrightarrow
 H_2(X^+,\widetilde B;\F)
\]
the lifted band traces disappear, since they lie in
$\widetilde B$. Each parallel disk contributes its assigned
signed translate of $e_u$, proving \eqref{norms}. The same
calculation downstairs uses the augmentation
$\varepsilon:\Z G\to\Z$ and integral coefficients.

Thus a class with coordinates $(x_j)$ upstairs maps to the
old class plus $(\sum_j x_j b_j)u$, with $b_j$ reduced modulo
$p$. The embedding preserves intersections of interior cycles.
Downstairs the change in the integral pairing on classes
$x,y$ is
\[
 \epsilon\,\ell(x)\ell(y),\qquad
 \ell(x)=\sum_j x_j\varepsilon(b_j).
\]
Every integral functional on $H_2(V;\Z)$ occurs, since
this group is the kernel of the handle boundary in degree
two and hence a direct summand of the free group of
two-chains. For two coordinate functionals $u,v$ we have
\[
 u\otimes v+v\otimes u
      =(u+v)^{\otimes2}-u^{\otimes2}-v^{\otimes2}.
\]
Thus sums and differences of squares generate all integral
symmetric forms without division by two. Repeating the operation with fresh auxiliary
balls realizes any required change.

Now take $b_j=0$ except on the last handle, where $b_j=1-g$
for $g\ne1$. The ordinary form is unchanged. The last
coordinate of $z$ is one, so the equivariant self-intersection
changes by
\[
        \epsilon(1-g)(1-g^{-1})=\epsilon(2-g-g^{-1}).
\]
Figure~\ref{bands} records the two lifted bands used here.
Since $\operatorname{cd}_{\Z}G$ is finite, $G$ is torsion-free.
The nonidentity elements therefore occur in distinct pairs
$g,g^{-1}$. Every self-adjoint element of augmentation zero
in $\F G$ is a linear combination of $2-g-g^{-1}$.
These operations reduce the form to its augmentation,
including when $p=2$. To prescribe a scalar without fixing
the ordinary form, first use $b_j=1$ on the last handle
alone to adjust the augmentation.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line width=.55pt]
\draw[fill=black!4] (0,0) ellipse (1.17 and .89);
\draw[fill=black!4] (5.0,.84) ellipse (.92 and .58);
\draw[fill=black!4] (5.0,-.84) ellipse (.92 and .58);
\foreach \s in {1,-1}{
 \draw[fill=white] (1.07,\s*.22)
  ..controls (2.05,\s*.22) and (3.15,\s*.73)..(4.16,\s*.73)
  --(4.16,\s*.95)
  ..controls (3.15,\s*.95) and (2.05,\s*.44)..(1.07,\s*.44)--cycle;
}
\node at (0,0) {$e$};
\node at (5,.84) {$+e_u$};
\node at (5,-.84) {$-g e_u$};
\node at (2.7,1.08) {$1$};
\node at (2.7,-1.08) {$g$};
\draw[->] (6.45,0)--(7.5,0);
\node[anchor=west] at (7.65,0) {$e'\mapsto e+(1-g)e_u$};
\end{tikzpicture}
\caption{Relative cores in the cover. The bands end over $1$
and $g$ and the two auxiliary disks have opposite orientations.
Only the lifted incidences are shown.}
\label{bands}
\end{figure}

\subsection{An integral class in the filling}
Write $D_p=S/\Z$ and let $\pi_X:X\to V$ be the covering.
For later use we specify the integral class that becomes
divisible in group homology.

\begin{lemma}\label{localclass}
The classifying map $V\to BG$ induces an isomorphism on
first homology and an exact sequence
\begin{equation}\label{local}
 0\longrightarrow H_2(V;\Z)
  \xrightarrow{\iota} H_2(G;\Z)
  \xrightarrow{\rho_0}D_p
  \longrightarrow H_1(V;\Z),
\end{equation}
where $\rho_0$ is onto. In the decomposition of
Corollary~\ref{nonfp} one may choose the coordinate on $S$
so that $\iota^{-1}(S)=\Z a$ with $a$ primitive and
$\iota(a)=1\in S$. For some $\alpha\in\F^\times$,
\[
           a\bmod p=\alpha\,(\pi_X)_*z,\qquad
           a\cdot a\equiv\alpha^2\varepsilon
                       (\lambda_{\F}(z,z))\pmod p .
\]
\end{lemma}

\begin{proof}
For $X\to V$, the Cartan--Leray spectral sequence
\cite[Chap.~VII]{Br} has just one nonzero term above the
bottom row, namely $D_p$ in bidegree $(0,1)$, by
\eqref{hom} and Shapiro's lemma. Its low-degree sequence
gives \eqref{local}. The last arrow is zero since its source
is divisible and its target finitely generated. This also
gives the first homology assertion.

The quotient $D_p/\rho_0(S)$ is divisible and is an image
of $\Z^{f_2}$, hence is zero. The kernel of $\rho_0|_S$ is
a subgroup of the finitely generated abelian group
$\im\iota$, so it is cyclic by clearing denominators in $S$.
It contains a power of $p$ since $\rho_0(1)$ has finite
$p$-power order. Its generator is therefore a unit in $S$.
Rescale the coordinate so that the kernel is $\Z$.
The resulting class $a$ is primitive, because
$H_2(V;\Z)/\Z a$ embeds in $\Z^{f_2}$.

The splitting
\[
 C_*(X_0;\F)=C_*(Z;\F)\oplus\F G z[2]
\]
uses the cycle of Proposition~\ref{extra}, where $[2]$
places a module in degree two. The projection to the first
summand lifts the augmentation into a free resolution and
hence induces the classifying map after taking coinvariants.
Thus the kernel of $H_2(V;\F)\to H_2(G;\F)$ is the line
spanned by $(\pi_X)_*z$. It contains the nonzero reduction
of $a$ since $pS=S$. Finally the ordinary intersection of
two projected cycles is the sum of the intersections of
one lift with all translates of the other. This gives
the stated congruence.
\end{proof}

\begin{proposition}\label{realize}
Given $c\in\Z$ prime to $p$ and a positive divisor $d$ of
$|c|$, one can choose the framed attaching link so that
\[
 a\cdot a=c,\qquad \{a\cdot x:x\in H_2(V;\Z)\}=d\Z,\qquad
 \lambda_{\F}(z,z)=\theta\,1,\quad \theta\in\F^\times .
\]
\end{proposition}

\begin{proof}
The identifications in Lemma~\ref{adjust} preserve the
classifying map up to homotopy, the coordinates of $a$
up to its chosen sign, and those of $z$. By \eqref{local},
$H_2(V;\Z)$ is free of rank $f_2+1\ge2$.
Extend $a$ to a basis. Prescribe an integral symmetric
form with first row $(c,d,0,\ldots,0)$. Lemma~\ref{adjust}
realizes this form and then removes the nonscalar part
of the equivariant self-intersection without altering it.
By Lemma~\ref{localclass} the resulting scalar is
$\theta=\alpha^{-2}(c\bmod p)$. In particular, once $c$
and the homology coordinates are fixed, $\theta$ is determined.
\end{proof}

\section{Reflection and duality}\label{reflection}

Choose the framed attaching circles as in Lemma~\ref{adjust}
with $\lambda_{\F}(z,z)=\theta\,1$ for some
$\theta\in\F^\times$. Write $P=\partial V$,
$c=a\cdot a$ and $d=\gcd\{a\cdot x:x\in H_2(V;\Z)\}>0$.
In particular $p\nmid c$. For the proof of Theorem~\ref{main}
one may take $\theta=1$.
Triangulate $\partial V$ and lift its barycentric subdivision
to $M$. This gives a locally finite flag triangulation of
the connected three-manifold $M$. Equivalently one can first
lift the triangulation and then subdivide. Each vertex has
one of four colors, given by the dimension of the simplex
it represents. Vertices of a simplex have distinct colors.
Number the colors from one to four in increasing order of
dimension. Let $W_M$ be the right-angled Coxeter group with one involution
for each vertex and commutation relations along the edges.
The deck transformations act by color-preserving diagram
automorphisms. Put
\[
   W^+=\ker\bigl(W_M\longrightarrow(C_2)^4\bigr),\qquad
   J=W^+\rtimes G ,
\]
where a generator maps to the basis vector of its color.
Lemma~\ref{separation} applies to the action of $G$ on
the graph of $M$. Thus $W_M\rtimes G$ and its subgroup $J$
are residually finite.

\subsection{The truncated complex}
Let $\Sigma$ be the cubical Davis complex with vertex set
$\calV=W_M$. Its cubes are cosets of subgroups generated by
cliques. We give $\Sigma$ the weak topology of its CW
structure. It is acyclic. Indeed it is the directed
union of the contractible Davis complexes on finite full
subgraphs \cite{Davis,Le}. We recall the action used in \cite[\S18]{Le}.
The group $J$ is the kernel of the extended coloring map on
$W_M\rtimes G$. It has exactly sixteen orbits on $\calV$.
Indeed $G$ preserves colors, and each color occurs. The
stabilizer $G_w$ of $w$ is $wGw^{-1}$, contained in $J$.
The link at $w$ is a copy $M_w$ of $M$, with the corresponding
action of $G_w$.

There are finitely many orbits of cubes since the link action
has finite quotient. The colors in $(C_2)^4$ of the vertices
of any one cube are distinct. A setwise stabilizer in $J$
therefore fixes each vertex of the cube. If its dimension is
positive, this fixes a vertex in the link at a corner, so
the stabilizer is trivial. Only the original vertices have
nontrivial point stabilizers.

At each corner $w$ of a cube take coordinates $x_i$ measured
from $w$ and cut along $\sum_i x_i=1/4$. The cuts agree on
common faces and give a finite polyhedral subdivision of
each cube. The pieces $\sum_i x_i\le1/4$ at $w$ form a
closed cone $K(w)$ on $M_w$. Distinct such cones are disjoint.
Put $K=\coprod_w K(w)$ and let $U$ be the complement of the
open cones. In the subdivided CW structure, $U$, $K$ and
their intersection are subcomplexes. The space $U$ is a
locally finite PL four-manifold with
\[
               \partial U=U\cap K=\coprod_{w\in\calV}M_w .
\]
Indeed the normal links of positive-dimensional cubes are
links of nonempty simplices of the triangulated three-manifold
$M$ without boundary and hence spheres. These links are finite
even though $M$ is noncompact. Connectedness follows by
joining successive truncated edges through the connected
vertex links. The action on $U$ is free and cocompact.
Subdivide each cube by its coordinate midplanes. At a vertex
$w$ the union of the resulting corner cubes, truncated at
$w$, is a collar of $M_w$. Indeed, in each cube write
$x_i=r y_i$, where $y_i\ge0$ and $\sum_i y_i=1$. The
remaining interval on the ray through $y$ is
\[
              \frac14\le r\le\frac{1}{2\max_i y_i}.
\]
These intervals agree on common faces. The ray meets the
mirror $x_s=1/2$ precisely when $y_s$ is maximal.
Orient this collar by the orientation of $M$ and the outward
radial coordinate, multiplied by $(-1)^{\ell(w)}$, where
$\ell$ denotes word length in $W_M$. For an edge labeled $s$ the two collars meet along
the mirror $x_s=1/2$. Changing the corner replaces $x_s$
by $1-x_s$ and leaves the other coordinates unchanged.
The two parametrizations of the mirror therefore agree.
The word lengths at the two ends have opposite parity, so
the induced boundary orientations are opposite.
The action of $G$ preserves the link orientation, and every
element of $W^+$ has even word length. Hence $J$ preserves
the orientation of $U$.

\subsection{Filling the boundary}
Let $Y=\coprod_{w\in\calV}X_w$, with $X_w$ a copy of $X$.
Identify $\partial X_w$ with $M_w$ by the vertex labels and put
\[
                     N=U\cup_{\partial U}Y .
\]
On $Y=\calV\times X$ the action of $(a,h)\in W^+\rtimes G$
is given by
\[
                      (w,x)\longmapsto(a h(w),h x).
\]
On the boundary this agrees with the action on the links.
Choose orientations of the copies of $X$ to reverse the
boundary orientations in the gluings. The choices alternate
with the word parity of $w$ and are preserved by $J$.
Thus $N$ is a connected oriented PL four-manifold without
boundary. The action of $J$ is free since each $G_w$ acts freely
on its copy of $X$. Compatible subdivisions of the truncated
cubes and of the lifted triangulations of $V$ give a locally
finite triangulation, with finitely many $J$-orbits of
simplices. The action is therefore proper and cocompact.
In particular $Q=N/J$ is a closed oriented four-manifold.
We do not assume that $N$ is simply connected.

Each $K(w)$ contracts radially to $w$. The contractions
on individual cubes agree on faces. They define a continuous
homotopy since the product of the CW complex $K(w)$ with
the unit interval has the product CW structure. In particular $H_i(K;A)=0$ for $i>0$
and any coefficient ring $A$. With the compatible subdivisions
above, the cells outside the respective subcomplexes give
canonical identifications of ordinary cellular chain complexes
\[
 C_*(N,Y;A)\cong C_*(U,\partial U;A)\cong C_*(\Sigma,K;A).
\]
Thus the homology sequence of $(\Sigma,K)$ and acyclicity
of $\Sigma$ give
\[
 H_i(N,Y;A)=0\quad(i\ge2),\qquad
 H_1(\Sigma,K;A)\longrightarrow H_0(K;A)
                    \quad\text{is injective}.
\]
The two boundary maps in degree one are obtained from the
boundary map for $(U,\partial U)$ by composing with the maps
on $H_0$ induced by $\partial U\to Y$ and $\partial U\to K$.
Both these maps on $H_0$ are isomorphisms since each piece
and its boundary link are connected. Thus the boundary map
for $(N,Y)$ is injective as well. The homology sequence gives
\begin{equation}\label{pieces}
            H_i(Y;A)\xrightarrow{\ \cong\ } H_i(N;A)
                         \qquad(i>0).
\end{equation}
This argument uses no local finiteness at the vertices of
$\Sigma$. We use compactly supported cochains only on $N$.

Fix a field $k$ and put $R'=kJ$. By Proposition~\ref{extra}
and \eqref{pieces}, the only possible nonzero positive
homology of $N$ is
\begin{equation}\label{middle}
 F=H_2(N;k)\cong\bigoplus_{[w]\in J\backslash\calV}
      R'\otimes_{kG_w}H_2(X_w;k)\cong
 \begin{cases}
 (R')^{16}&\operatorname{char} k=p,\\
 0&\operatorname{char} k\ne p .
 \end{cases}
\end{equation}
In characteristic $p$, let $z_i$ be the classes obtained
from the chosen generator for one filling in each orbit.
Represent them in the interiors of the fillings. A translate
of one of these cycles can meet another only in the same
piece. In that case the translating element lies in the
corresponding stabilizer. Lemma~\ref{adjust} therefore gives
\begin{equation}\label{diag}
     \sum_{g\in J}(z_j\cdot g z_i)\,g
                    =\epsilon_i\theta\delta_{ij},\qquad
                    \epsilon_i\in\{1,-1\}.
\end{equation}
The sign accounts for the orientation of the filling.

\subsection{Splitting off the middle homology}\label{split}
Write $C_*=C_*(N;k)$, a finite free $R'$-complex.
For a compactly supported cellular cochain $c$ the formula
\begin{equation}\label{cochain}
                 \Phi_c(x)=\sum_{g\in J}c(g^{-1}x)g
\end{equation}
defines a left $R'$-linear cochain on $C_*$. The sum is finite since the action is proper. Conversely,
taking the coefficient of the identity gives a compactly
supported cochain since there are finitely many cell orbits. These operations
identify $\Hom_{R'}(C_*,R')$ with the compactly supported
cellular cochains. The right action of $h\in J$
on cochains is given by $(c\cdot h)(x)=c(hx)$. In fact
\[
       \Phi_c(hx)=h\Phi_c(x),\qquad
       \Phi_{c\cdot h}(x)=\Phi_c(x)h .
\]
Thus by manifold duality
\[
     H^q(\Hom_{R'}(C_*,R'))\cong H_c^q(N;k)
                              \cong H_{4-q}(N;k),
\]
where the last group is made a right module by inversion.
There is no orientation twist since $J$ preserves the
orientation of $N$.

Let $F[2]$ denote $F$ placed in degree two. Choose cellular
cycles for the $z_i$ and send the basis of $F[2]$ to them,
giving a chain map $s:F[2]\to C_*$. Take compactly supported
two-cocycles $c_i$ Poincar\'e dual to $z_i$. Evaluation in
\eqref{cochain} gives
\[
 \Phi_{c_i}(z_j)
    =\sum_g (g^{-1}z_j\cdot z_i)g
    =\epsilon_i\theta\delta_{ij}
\]
by \eqref{diag}. In degrees other than two put $r=0$, and set
\[
                   r(x)=\sum_i (\epsilon_i\theta)^{-1}\Phi_{c_i}(x)z_i
                        \qquad (x\in C_2).
\]
The cocycle identity makes $r$ a chain map to $F[2]$ and
$rs=\mathrm{id}_{F[2]}$. If $F=0$ the maps are zero. Moreover the classes
of the $\Phi_{c_i}$ form a right basis of the degree two
cohomology by duality and \eqref{middle}. In this basis and
the dual basis of $\Hom_{R'}(F,R')$, restriction along $s$
has matrix $\operatorname{diag}(\epsilon_i\theta)$, so it induces
an isomorphism in degree two.

Put $P_*=\ker r$. We have a splitting of chain complexes
\begin{equation}\label{splitting}
                    C_*=P_*\oplus s(F[2]).
\end{equation}
By \eqref{pieces} and the choice of $s$, the augmentation
makes $P_*$ a finite projective resolution of $k$.
All its terms are finite free except possibly $P_2$, and
$P_2\oplus F\cong C_2$. Adding the contractible complex
$F\xrightarrow{1} F$ in degrees two and one makes it finite
free. On applying $\Hom_{R'}(-,R')$ the summand $s(F[2])$
accounts for the entire middle cohomology. We obtain
\[
 H^q(J;kJ)=H^q(\Hom_{R'}(P_*,R'))\cong
 \begin{cases}
     k & q=4,\\
     0 & q\ne4 .
 \end{cases}
\]
The right action in degree four is trivial since it is the
one on $H_0(N;k)$ under duality. This proves
Theorem~\ref{main}(i).

\subsection{Euler characteristic}
Tensor \eqref{splitting} with the trivial right $kJ$-module
$k$. The left side becomes the cellular complex of $Q$,
and $k\otimes_{kJ}P_*$ computes $H_*(J;k)$. Hence
\[
            \chi_k(J)=\chi(Q)-\rank_{kJ}F .
\]
The first term is independent of the field. Equation
\eqref{middle} proves Theorem~\ref{main}(iii).

The projection $J\to G$ has a section. Thus $H_2(G;\Z)$
is a direct summand of $H_2(J;\Z)$ and Corollary~\ref{nonfp}
already excludes type $\FP_2(\Z)$. We next compute
$H_2(J;\Z)$ explicitly.

\section{Integral homology}\label{homsec}

Let $b_i=\dim_\Q H_i(Q;\Q)$. Recall that $S=\Z[1/p]$
and write $D_p=S/\Z$.

\begin{lemma}\label{Hone}
For each color $c$ let $n_c$ be the number of $G$-orbits
of vertices of color $c$ in $M$. The group $H_1(J;\Z)$ is
free abelian of rank
\[
                     5(f_0+1)+\sum_{c=1}^4(n_c-1).
\]
\end{lemma}

\begin{proof}
Let $M_c$ be the set of vertices of color $c$ in $M$, and
put $I_c=\ker(\Z[M_c]\to\Z)$. We claim that as $G$-modules
\begin{equation}\label{color}
                         H_1(W^+;\Z)\cong\bigoplus_c I_c .
\end{equation}
The action of $W^+$ on the Davis complex $\Sigma$ is free.
Since $\Sigma$ is acyclic, the left side is computed by
the cellular chains of $\Sigma/W^+$. Its vertices are the
sixteen color vectors. An edge labeled by $u\in M_c$ runs
between vectors differing in coordinate $c$. Orient it from
zero to one in that coordinate and write $e_u(\epsilon)$, where $\epsilon$
records the other three coordinates. Sending this edge to $u$
annihilates square boundaries and sends cycles into the
right side of \eqref{color}, since the total change in each coordinate is zero.

For distinct colors $c,d$, the induced two-color graph in $M$
is connected. Indeed the tetrahedra of a connected triangulated
three-manifold are connected by passages across triangular
faces, as seen by a path in general position. Each tetrahedron
contains one edge of these two colors, and successive such
edges have at least one endpoint in common.
Fix the two coordinates other than $c,d$. For adjacent $u\in M_c$,
$v\in M_d$, the square relation on oriented edges gives
\[
                  \Delta_d e_u=\Delta_c e_v
                           \pmod{\im\partial_2},
\]
where $\Delta_d$ denotes the value at coordinate $d$ equal
to one minus the value at zero, and similarly for $\Delta_c$.
Connectedness shows that $\Delta_d e_u$ is independent of
$u\in M_c$. Hence $e_u(\epsilon)-e_{u'}(\epsilon)$ for
$u,u'\in M_c$ is independent of $\epsilon$ modulo boundaries.
These differences realize every element of $I_c$. Choose
one reference label of each color in a common tetrahedron.
Subtracting the differences with these reference labels
reduces any cycle to one in the standard four-cube on the
reference labels. Such a cycle bounds a sum of squares. The
differences with the reference labels map to a basis of
$\bigoplus I_c$, proving \eqref{color}. The label map is
$G$-equivariant.

Since the $G$-action on $M_c$ is free with $n_c$ orbits,
the homology sequence of its augmentation gives
\[
       0\longrightarrow H_1(G;\Z)\longrightarrow (I_c)_G
                    \longrightarrow\Z^{n_c-1}\longrightarrow0 .
\]
Abelianizing $J=W^+\rtimes G$ now gives the free abelian
group $H_1(G;\Z)\oplus\bigoplus_c (I_c)_G$.

The rank formula follows from Corollary~\ref{nonfp}.
\end{proof}

\begin{proposition}\label{integral}
We have $b_2\ge16$ and
\[
  H_i(J;\Z)\cong
    \begin{cases}
       \Z & i=0,4,\\
       \Z^{b_1} & i=1,3,\\
       S^{16}\oplus\Z^{b_2-16} & i=2,\\
       0 & i>4 .
    \end{cases}
\]
\end{proposition}

\begin{proof}
Equations \eqref{hom} and \eqref{pieces} give
$H_i(N;\Z)=0$ for $i>1$ and
$H_1(N;\Z)\cong(\Z J\otimes_\Z D_p)^{16}$. The
Cartan--Leray spectral sequence for the free action on $N$
\cite[Chap.~VII]{Br} has
\[
 E^2_{a,b}=H_a(J;H_b(N;\Z))\ \Longrightarrow\ H_{a+b}(Q;\Z).
\]
Above the bottom row its only nonzero term is
$E^2_{0,1}=D_p^{16}$ by Shapiro's lemma for the trivial subgroup.
Let $\kappa:Q\to BJ$ classify the covering $N\to Q$. The edge
homomorphism $\kappa_*:H_i(Q;\Z)\to H_i(J;\Z)$ is therefore
an isomorphism for $i\ge3$. The map from $D_p^{16}$ to
$H_1(Q;\Z)$ is zero since the target is finitely generated
and the image is divisible. Thus the edge map is also an
isomorphism for $i=1$, and we have
\begin{equation}\label{extension}
 0\longrightarrow A=H_2(Q;\Z)\xrightarrow{\kappa_*} B=H_2(J;\Z)
                  \xrightarrow{\ \rho\ } D_p^{16}\longrightarrow0 .
\end{equation}
Here $\rho$ is the differential $d^2_{2,0}$. By
Lemma~\ref{Hone} and the edge isomorphism in degree one,
the closed oriented four-manifold $Q$ has torsion-free
first homology. Integral duality and universal coefficients give
$A\cong\Z^{b_2}$ and $H_3(Q;\Z)\cong\Z^{b_1}$.
Over $\F$ the splitting \eqref{splitting} after passage to
coinvariants gives
$H_3(J;\F)\cong H_3(Q;\F)$, of dimension $b_1$. Since
$H_3(J;\Z)\cong\Z^{b_1}$, universal coefficients give
$\operatorname{Tor}^{\Z}_1(B,\F)=B[p]=0$, where $B[p]$
denotes the subgroup killed by $p$. Equation \eqref{extension} excludes torsion at
all other primes.

Choose one representative $w_i$ for each of the sixteen
vertex orbits. Identify $X_{w_i}/G_{w_i}$ with $V$, and
write $a_i\in A$ for the image of the class $a$ of
Lemma~\ref{localclass} in this copy of $V$ in $Q$.
The inclusion of the corresponding covers is equivariant
for the embedding $\iota_i:G_{w_i}\to J$. By \eqref{pieces}
it includes the corresponding summand of first homology.
Passing to coinvariants gives the coordinate inclusion
$j_i:D_p\to D_p^{16}$. Naturality of the edge maps and
$d^2_{2,0}$ gives the following commutative diagram,
where $G_{w_i}$ is identified with $G$ and $\nu_i:V\to Q$
is the inclusion of the filling.
\[
\begin{CD}
 H_2(V;\Z) @>{\iota}>> H_2(G;\Z) @>{\rho_0}>> D_p\\
 @V{(\nu_i)_*}VV      @V{(\iota_i)_*}VV       @V{j_i}VV\\
 A @>{\kappa_*}>> B @>{\rho}>> D_p^{16}.
\end{CD}
\]
Take the
coordinate on $S$ fixed in Lemma~\ref{localclass}. The
sum of the restrictions of $(\iota_i)_*$ to $S$ defines
$\psi:S^{16}\to B$ with $\psi(e_i)=\kappa_*a_i$.
The composite $\rho\psi$ is onto with kernel $\Z^{16}$.

Identify $A$ with its image in $B$. The map
$(x,y)\mapsto x+\psi(y)$ from $A\oplus S^{16}$ onto $B$
has kernel generated by the pairs $(a_i,-e_i)$, since
any pair in the kernel has $y\in\Z^{16}$. Thus
\begin{equation}\label{adjoin}
    B\cong (A\oplus S^{16})/
                \langle (a_i,-e_i):1\le i\le16\rangle_{\Z}.
\end{equation}

Apply the snake lemma to multiplication by $p$ on
\eqref{extension}. Since $B[p]=0$, the connecting map
\[
  \delta:D_p^{16}[p]\longrightarrow A/pA,\qquad
                  \rho(b)\longmapsto pb\bmod pA
\]
is injective. The isomorphism $S^{16}/\Z^{16}\cong D_p^{16}$
induced by $\rho\psi$ shows that the elements
$\rho\psi(e_i/p)$ form an $\F$-basis of $D_p^{16}[p]$.
Their images under $\delta$ are the classes of the $a_i$.

It follows that $b_2\ge16$ and that the integer matrix with
columns $a_i$ has sixteen nonzero Smith invariants $d_i$,
all prime to $p$. A change of basis in $\Z^{16}$ extends to
$S^{16}$, so the same column operations may be used in the
presentation of $B$. Each diagonal entry gives a summand
\[
          (\Z\oplus S)/\Z(d_i,-1)\ \cong\ S,\qquad
                          [(x,y)]\longmapsto x+d_i y .
\]
Indeed $\gcd(d_i,p)=1$ gives $\Z+d_i S=S$, and $d_i y\in\Z$
for $y\in S$ implies $y\in\Z$. The remaining $b_2-16$
generators of $A$ give the free abelian summand. The other
degrees follow from the edge isomorphisms above.
\end{proof}

Proposition~\ref{integral} gives Theorem~\ref{main}(ii)
with $r=b_2-16$ and completes the proof of the theorem.

\subsection{The free rank and the cap product}
Let $m_j$ count the $j$-simplices in the colored
triangulation of $P=\partial V$. Before barycentric
subdivision the face numbers are $n_1,n_2,n_3,n_4$ of
Lemma~\ref{Hone}. In particular $m_0=\sum n_i$.
Counting a positive-dimensional cube together with a
marked corner gives $16m_{j-1}/2^j$ orbits of $j$-cubes.
Each such cube contributes $(-1)^j$ to the relative
Euler characteristic of $(U/J,\partial U/J)$. Indeed its
truncation is a closed $j$-ball. Its cut faces lie in the
boundary subcomplex and all other proper faces come from
lower-dimensional cubes. Subdivision does not change this
relative contribution. Adding the sixteen fillings gives
\[
 \chi(Q)=16\chi(V)-8m_0+4m_1-2m_2+m_3
        =16\chi(V)-4m_0+m_3 .
\]
Here $m_2=2m_3$ and $\chi(P)=0$. Likewise $n_3=2n_4$,
$n_2=n_1+n_4$, so $m_0=2n_1+4n_4$ and $m_3=24n_4$.
Since $\chi(V)=1+f_2-f_0$ and $\chi(Q)=2-2b_1+b_2$,
Lemma~\ref{Hone} gives
\begin{equation}\label{rankformula}
                 r=b_2-16=16f_2-6f_0-4n_1+16n_4 .
\end{equation}

The edge isomorphism in degree four gives a generator
$u=\kappa_*[Q]\in H_4(J;\Z)$.

\begin{corollary}\label{cap}
With trivial coefficients there is an exact sequence
\[
 0\longrightarrow H^2(J;\Z)
   \xrightarrow{\ \alpha\mapsto u\frown\alpha\ }
 H_2(J;\Z)\longrightarrow S^{16}\longrightarrow0 .
\]
\end{corollary}

\begin{proof}
Put $A=H_2(Q;\Z)$ and $L=\sum_i\Z a_i\subseteq A$.
The cycles $a_i$ have representatives in disjoint filling
interiors. Their Gram matrix is diagonal with entries
$\pm c$, where $c=a\cdot a$ is prime to $p$ by
Lemma~\ref{localclass}. By \eqref{adjoin} and
$\Hom_\Z(S,\Z)=0$, restriction identifies the integral
functionals on $H_2(J;\Z)$ with the functionals on $A$
annihilating $L$. Both first homology groups are free.
Thus universal coefficients and duality on $Q$ identify
$H^2(J;\Z)$ with $L^\perp$ by
$\alpha\mapsto[Q]\frown\kappa^*\alpha$. By naturality
the required cap product is the restriction of the
injection $\kappa_*$ to $L^\perp$.

The quotient $A/L^\perp$ is free of rank sixteen, being
the image of $x\mapsto(x\cdot a_i)_i$ in $\Z^{16}$
and containing $c\Z^{16}$. In this quotient the images
of the $a_i$ are independent modulo $p$, by pairing with
each $a_j$. Quotienting \eqref{adjoin} by $L^\perp$ and
applying the same Smith calculation as in
Proposition~\ref{integral} gives $S^{16}$.
\end{proof}

\begin{corollary}\label{higher}
For each $n\ge4$ there is a residually finite group which
is an orientable $\PD_n(k)$-group over every field and fails $\FP_2(\Z)$.
For $n>4$ the example has Euler characteristic zero over
every field.
\end{corollary}

\begin{proof}
Take $J_p\times\Z^{n-4}$. Over $k$ tensor the finite free
resolution for $J_p$ with the cellular resolution from the
universal cover of the $(n-4)$-torus. The group-ring dual
of this total complex is the tensor product of the two
duals, since the terms are finite free. The K\"unneth
formula gives the trivial module $k$ in degree
$n$ and zero elsewhere. The torus contributes a factor
zero to the Euler characteristic if $n>4$. The retraction
onto $J_p$ preserves the integral homology obstruction,
and direct products preserve residual finiteness.
\end{proof}

\section{Change of the coefficient ring}\label{coefficients}

We keep a single prime $p$. All coefficient rings are
commutative with identity and nonzero. We use $A[1/p]$
also when this localization is zero.

\begin{theorem}\label{rings}
Let $H$ be $G_p$ or $J_p$, or any subgroup of finite
index in either group. For a ring $A$ the following
conditions are equivalent.
\begin{enumerate}
\item $H$ is of type $\FP_2(A)$.
\item $A[1/p]$ is a finitely generated $A$-module.
\item $p^mA=p^{m+1}A$ for some $m\ge1$.
\item $A$ is a product $A_u\times A_n$ in which $p$
is a unit in $A_u$ and nilpotent in $A_n$. A zero factor
may be omitted.
\item $H$ is of type $\FP(A)$.
\end{enumerate}
For $H$ of finite index in $J_p$ the conditions are also
equivalent to orientable $\PD_4(A)$. In both cases $H$ is
of type $\FL(A)$ precisely when $p$ is a unit or nilpotent
in $A$ itself.
\end{theorem}

\begin{proof}
We first record that type $\FP_2(A)$ passes in both
directions between a group $K$ and a subgroup $H$ of finite
index. Restriction proves one direction. For the other,
put $\Omega=K/H$ and use the exact augmented complex
with terms $A[\Omega^{i+1}]$ and differential the
alternating sum of the coordinate deletions. Inserting a
fixed element of $\Omega$ contracts it over $A$. Each term
is a finite sum of modules induced from trivial modules
of finite-index subgroups of conjugates of $H$, by the
orbit decomposition. Thus each term is of type $\FP_2$
over $AK$. The image of the second differential is finitely
generated, so the image of the first is $\FP_1$ and the
augmentation target is $\FP_2$. Here we use the elementary
fact that in a short exact sequence with first two modules
of types $\FP_{i-1}$ and $\FP_i$, the last is $\FP_i$,
by taking the mapping cone of a lift to projective
resolutions.

It suffices for necessity to take $K=G_p$ or $J_p$.
Take coinvariants of a projective resolution finite through
degree two, and write $C_i,Z_i,B_i$ for the resulting
terms, cycles and boundaries. Then $C_0,C_1,C_2$ are
finitely generated projective $A$-modules, and $H_0,H_1$
are finite free by the integral calculations. Splitting
successively
\[
  C_0\to H_0,\qquad C_1\to B_0,\qquad
  Z_1\to H_1,\qquad C_2\to B_1
\]
shows that $Z_2$ is a summand of $C_2$. Thus $H_2(K;A)$
is finitely generated, without any Noetherian hypothesis.
Since $H_1(K;\Z)$ is free, $H_2(K;A)$ is
$H_2(K;\Z)\otimes_\Z A$, which has $A[1/p]$ as a direct
summand. This proves \textup{(ii)}.

A finite generating set has a common denominator $p^s$.
Writing $1/p^{s+1}=a/p^s$ in the localization gives
$p^m(1-pa)=0$ for some $m\ge1$. This is precisely
\textup{(iii)}. The ideals $(p^m)$ and $(1-pa)$ are
comaximal with zero product, so
\[
                    A\cong A/(1-pa)\times A/(p^m).
\]
Conversely, in \textup{(iv)} the localization is $A_u$,
giving \textup{(ii)}.

Suppose first that $p$ is invertible. Tensoring
$0\to\Z\to S\to D_p\to0$ with $A$ shows that both
$D_p\otimes_\Z A$ and $\Tor^\Z_1(D_p,A)$ vanish.
Thus $X_0$ and $N$ are $A$-acyclic, and their augmented
chains give finite free resolutions. Compactly supported
duality on $N$ gives orientable duality in dimension four.

Suppose next that $p^m=0$ in $A$. Since $S$ is flat and
$S\otimes_\Z A=0$, the complex $Z$ is $A$-acyclic.
Its augmented chains resolve the trivial module for $G_p$.
Projection onto the last relative two-cell identifies
$H_2(X;A)$ with $AG_p$ by the argument of
Proposition~\ref{extra}. Its generator reduces modulo $p$
to the scalar extension of $z$ over $A/pA$.
By \eqref{pieces}, $H_2(N;A)$ is free of rank sixteen
over $AJ_p$, with no other positive homology. Its
equivariant intersection matrix reduces modulo $p$ to
the invertible diagonal matrix in \eqref{diag}.
It is invertible over $AJ_p$ since the ideal $pAJ_p$ is
nilpotent. Indeed multiplying by a lift of the inverse
on either side gives a matrix $1+E$ with $E^m=0$.

The compactly supported cochain description in
Section~\ref{split} works over $A$. The evaluation map
from the chosen dual cocycles, restricted to the lifted
homology basis, now has an invertible matrix. Composing
the evaluation map with the inverse of this restriction
gives a chain retraction. The dual restriction is an
isomorphism on middle cohomology by the same basis
calculation. Thus \eqref{splitting} and the stabilization
in degrees two and one give a finite free resolution and
orientable duality. In both cases the resolutions restrict
to finite free resolutions on finite-index subgroups.
The duality for a subgroup also follows by Shapiro's
lemma, since induction and coinduction agree at finite
index. The resulting group-ring isomorphism respects
the right subgroup action.

Combining the resolutions over the two factors gives
finite projective resolutions, and the duality holds
componentwise. This proves \textup{(v)} and the duality
assertion. Both imply \textup{(i)} by definition.

Finally, if both factors are nonzero, a finite free
resolution over $AH$ would yield resolutions of the same
ranks over any two residue fields. Indeed the augmented
resolution splits as a complex of $A$-modules. Choose a
residue field on each factor. One has characteristic $p$
and the other does not. By Theorems~\ref{main} and
\ref{small}, their Euler characteristics differ even
after restriction, since restriction multiplies free ranks
by the index. This contradiction proves the assertion
about type $\FL(A)$.
\end{proof}

\begin{corollary}\label{ringcap}
Let $J=J_p$ and put $u_A=\kappa_*[Q]_A$. Then $J$ is an
orientable $\PD_4(A)$-group if and only if $H_2(J;A)$ is
finitely generated over $A$. This is also equivalent to
surjectivity of the cap product
\[
            u_A\frown - :H^2(J;A)\longrightarrow H_2(J;A).
\]
In this case the map is an isomorphism.
\end{corollary}

\begin{proof}
By naturality the map factors through $H_2(Q;A)$, a finite
free $A$-module, so surjectivity implies finite generation.
The latter implies Theorem~\ref{rings}\textup{(ii)}.
For the converse work over one factor of \textup{(iv)}.
Tensor \eqref{adjoin} with $A$ and use freeness of first
homology. If $p$ is invertible, $\kappa_*$ is an isomorphism
in degree two. If $p$ is nilpotent, $\kappa_*$ is onto with
kernel generated by the images of the $a_i$. Their Gram
matrix has diagonal entries $\pm c$, which are units since
$p\nmid c$. In both cases the kernel is a nonsingular
summand. By universal coefficients $\kappa^*$ identifies
$H^2(J;A)$ with its annihilator. Manifold duality takes this
annihilator onto the orthogonal complement of the kernel,
on which $\kappa_*$ is an isomorphism.
\end{proof}

\begin{example}
Every ring of positive characteristic satisfies
Theorem~\ref{rings}\textup{(iii)} by the Chinese remainder
theorem. In particular $J_p$ has duality over $\Z/pq\Z$
for a prime $q\ne p$ but has no finite free resolution there.
Neither the $p$-adic integers $\Z_p$ nor
$\prod_{j\ge1}\Z/p^j\Z$ satisfies the condition, since
the powers of the ideal $(p)$ do not stabilize.
With ordinary homology of discrete groups the comparison
\[
 H_2(J_p;\Z_p)\longrightarrow
           \varprojlim_j H_2(J_p;\Z/p^j\Z)
\]
is the projection $\Q_p^{16}\oplus\Z_p^r\to\Z_p^r$
under Proposition~\ref{integral}.
\end{example}

\section{Finite-index subgroups}\label{finite}

Fix a prime $p$ and write $S=\Z[1/p]$ and $D_p=S/\Z$.
In this section homology without coefficients is integral.
Neither of the following results requires the subgroup
to be normal.

For a torsion-free abelian group $B$ put
\[
             U(B)=\bigcap_{j\ge1}p^jB .
\]
Division by $p$ is unique when possible, so $pU(B)=U(B)$
and $U(B)$ is an $S$-module. The quotient $B/U(B)$ is
torsion-free. Indeed, if $nb\in U(B)$ for $n>0$, we may
cancel all factors of $p$ in $n$. For the remaining factor
use B\'ezout's identity modulo $p^j$ for each $j$ to obtain
$b\in p^jB$.

\subsection{Subgroups of the height kernel}

\begin{proposition}\label{finiteG}
Let $H\le G_p$ have index $h<\infty$ and put
$b_1(H)=\dim_\Q H_1(H;\Q)$. Then
\[
 H_2(H)\cong S^h\oplus\Z^s,\qquad
 s=h\chi_{\F}(G_p)+b_1(H)-1 .
\]
Moreover $H_i(H)=0$ for $i>2$ and
$\chi_\Q(H)-\chi_{\F}(H)=h$.
\end{proposition}

\begin{proof}
Write $G=G_p$ and use the complexes $C,D,W$ of
Section~\ref{chainsection}. The sequence
$0\to C\to D\to W\to0$ splits in each degree over $\Z H$
by Lemma~\ref{quotient}. Thus it remains exact on taking
$H$-coinvariants, denoted by a subscript $H$. As a right
$\Z T$-module, $\Z[H\backslash\Gamma]$ is free on
representatives of $H\backslash G$. Hence $D_H$ consists
of $h$ copies of the shifted augmented chain complex of
$L$. Since $C$ resolves $\Z$ over $\Z H$, we obtain
$H_i(H)=0$ for $i>2$ and an exact sequence
\begin{equation}\label{heighttransfer}
 0\longrightarrow A=H_3(W_H)\longrightarrow B=H_2(H)
   \xrightarrow{q} S^h\longrightarrow H_2(W_H).
\end{equation}
The complex $W_H$ is finite free over $\Z$ and ends in
degree three. Thus $A$ is finite free and $B$ is
torsion-free. The image of $S^h$ in $H_2(W_H)$ is a
finitely generated abelian group on which multiplication
by $p$ is onto. It is therefore finite of order prime to
$p$. In particular, if $px\in I=q(B)$ for $x\in S^h$,
then $x\in I$. Thus $I$ is a finite-index $S$-submodule
of $S^h$, free of rank $h$.

We construct an endomorphism of \eqref{heighttransfer} which
vanishes on $A$ and acts on $I$ as a nonzero scalar.
The group $G$ is finitely generated by the covering in
Proposition~\ref{extra}. The intersection $K$ of its
subgroups of index $h$ is therefore characteristic of
finite index and is contained in $H$. In particular
$K\triangleleft\Gamma$. Let $r$ be the order of the
automorphism of $G/K$ induced by $t$ and let $e$ be the
exponent of $G/K$. Put $m=re$ and $\tau=t^m$. As $t^r$
is central modulo $K$, each vertex generator $v$ satisfies
\[
 v^mt^{-m}\equiv(v^rt^{-r})^e\equiv1\pmod K ,
\]
where $v^rt^{-r}\in G$. In particular $\tau$ normalizes
$H$ and acts on the three complexes of coinvariants.
For all $\gamma\in\Gamma$ and every vertex generator $v$,
\[
              H\tau\gamma=H\gamma\tau=H\gamma v^m .
\]
The first equality uses centrality of $\tau$ modulo $K$.
For the second, $\gamma\tau v^{-m}\gamma^{-1}\in K\le H$.
Thus on $\Z[H\backslash\Gamma]$ left multiplication by
$\tau$ agrees with right multiplication by any such $v^m$.

On the summand of $(D_3)_H$ for a triangle $\sigma$ the
operator $P=(\tau-1)^3$ therefore acts by right
multiplication by
\[
       \prod_{v\in\sigma}(v^m-1)
       =\left(\prod_{v\in\sigma}(1+v+\cdots+v^{m-1})\right)Q_\sigma .
\]
It follows that $P$ kills $(W_3)_H$ and hence $A$.
On $H_2(D_H)$ right multiplication by $t^m$ on the first
tensor factor translates $L$ by $m$ on the second. Thus
$\tau$ acts on each copy of $S$ by $p^{-m}$, and $P$ acts
by $\mu=(p^{-m}-1)^3$.

The map $q$ identifies $PB$ with $\mu I$. Indeed, if
$q(Pb)=0$ then $\mu q(b)=0$, so $b\in A$ and $Pb=0$.
Since $I/\mu I$ is finite, \eqref{heighttransfer} shows
that $B/PB$ is finitely generated. We have $PB\subset U(B)$
because $\mu I$ is an $S$-module. Also
$A\cap p^jB=p^jA$ since $I$ is torsion-free. Hence
$A\cap U(B)=0$. Thus $q$ embeds $U(B)$ in $I$ with
image containing $\mu I$. It follows that $U(B)\cong S^h$.
The quotient $B/U(B)$ is finitely generated and
torsion-free, hence free abelian, and the extension splits.

Restriction of a finite free resolution to $H$ multiplies
each rank by $h$. This proves the assertion on Euler
characteristics. Comparing
$1-b_1(H)+h+s=\chi_\Q(H)$ with
$h(\chi_{\F}(G)+1)$ gives the formula for $s$.
\end{proof}

\subsection{Finite covers of the closed four-manifold}

\begin{theorem}\label{finiteJ}
Let $H\le J_p$ have index $h<\infty$. Put $Q_H=N/H$,
$b=\dim_\Q H_2(Q_H;\Q)$ and let $T_H$ be the torsion
subgroup of $H_1(Q_H)$. Then $b\ge16h$ and
\[
          H_2(H)\cong S^{16h}\oplus\Z^{b-16h}\oplus T_H .
\]
The classifying map $Q_H\to BH$ induces an isomorphism
on integral homology in all other degrees. In particular,
$\tors H_2(H)\cong\tors H_1(H)$ as abstract abelian groups.
Moreover
$\chi_\Q(H)-\chi_{\F}(H)=16h$.
\end{theorem}

\begin{proof}
Write $l=16h$. Restricting the $J_p$-action on $N$ to
$H$ gives $H_1(N)\cong(\Z H\otimes_\Z D_p)^l$ and
$H_i(N)=0$ for $i>1$. The argument of
Proposition~\ref{integral} gives the edge isomorphisms
outside degree two and an exact sequence
\begin{equation}\label{coverextension}
  0\longrightarrow A=H_2(Q_H)\longrightarrow B=H_2(H)
                  \xrightarrow{\rho} D_p^l\longrightarrow0 .
\end{equation}
The Euler characteristic assertion follows by restriction
as in Proposition~\ref{finiteG}.

By integral duality on $Q_H$ and universal coefficients
the torsion subgroup $T$ of $A$ is isomorphic to
$\Ext^1_\Z(T_H,\Z)\cong\Hom_\Z(T_H,\Q/\Z)$. This finite
group is noncanonically isomorphic to $T_H$.
To show that $T$ is the full torsion subgroup of $B$,
let $R_j=\Z/p^j\Z$ for $j\ge1$. Restrict the splitting
of the cellular complex of $N$ over $R_j$ in the proof
of Theorem~\ref{rings} to $H$ and take
coinvariants. The summand removed is concentrated in degree
two. Hence $H_3(Q_H;R_j)\cong H_3(H;R_j)$. For
$Y=Q_H$ and $Y=BH$ we have
\[
 0\longrightarrow H_3(Y)\otimes R_j\longrightarrow
 H_3(Y;R_j)\longrightarrow H_2(Y)[p^j]\longrightarrow0 .
\]
The left terms agree by the integral isomorphism in
degree three. Comparison of orders gives
\[
                      |A[p^j]|=|B[p^j]| .
\]
These orders are finite since $Q_H$ is compact. Thus
$A[p^j]=B[p^j]$ under \eqref{coverextension}. All torsion
of order prime to $p$ in $B$ lies in $A$ by the same
sequence. This proves the claim.

For representatives $w$ of the $H$-orbits of vertices of
$\Sigma$, put $H_w=H\cap G_w$ and $h_w=[G_w:H_w]$.
Each of the sixteen $J_p$-orbits contributes a sum of
indices equal to $h$, by partitioning $H\backslash J_p$
into right $G_w$-orbits for a fixed representative of
that $J_p$-orbit. Thus $\sum_w h_w=l$. Equivalently,
\[
 H_1(N)_H=\bigoplus_w H_1(X_w)_{H_w}
                       \cong\bigoplus_w D_p^{h_w}
\]
by \eqref{pieces}. Indeed, $H_1(X_w)$ restricted to $H_w$
is a sum of $h_w$ copies of $\Z H_w\otimes_\Z D_p$.
By Shapiro's lemma the local sequence for
$X_w\to X_w/H_w$ gives
\[
   H_2(H_w)\xrightarrow{\rho_w}D_p^{h_w}
                       \longrightarrow H_1(X_w/H_w).
\]
The last group is finitely generated, so the second arrow
vanishes. By Proposition~\ref{finiteG}, $H_2(H_w)$ is the
sum of $S^{h_w}$ and a finite rank free abelian group.
The restriction of $\rho_w$ to $S^{h_w}$ is still onto,
since the quotient by its image is divisible and finitely
generated. Naturality for $X_w\hookrightarrow N$ identifies
the composite $H_2(H_w)\to B\xrightarrow{\rho}D_p^l$
with $\rho_w$ followed by the inclusion of its summand.

Set $\bar A=A/T$, $\bar B=B/T$ and $U=U(\bar B)$.
The images of the local $S^{h_w}$ in $\bar B$ lie in
$U$. Thus $U$ maps onto $D_p^l$, and $\bar B/U$ is a
quotient of $\bar A$. It is finitely generated and
torsion-free, hence free abelian. Now $\bar B$ embeds in
$S\otimes_\Z\bar B\cong S\otimes_\Z\bar A\cong S^b$ by
\eqref{coverextension}. Consequently $U$ is free of
finite rank over $S$. The snake lemma for multiplication
by $p$ on the sequence modulo $T$ gives
\[
  0\longrightarrow \F^l\longrightarrow\bar A/p\bar A
            \longrightarrow\bar B/p\bar B\longrightarrow0 .
\]
Since $pU=U$, the free abelian group $\bar B/U$ has rank
$b-l$. It follows by taking rational ranks that
$U\cong S^l$ and $\bar B\cong S^l\oplus\Z^{b-l}$.

Finally the projection $B\to\bar B$ splits. For each
copy of $S$ choose lifts $x_j$ of $p^{-j}$ for $j\ge0$
with $px_{j+1}=x_j$. Indeed, each set of lifts is finite
since $T$ is finite. Every finite initial string of these
relations can be satisfied by lifting its last term and
multiplying backwards by $p$. The tree of such strings
is finitely branching and has an infinite branch.
The resulting lifts define a section on $S$, and the
free abelian summand lifts directly.
\end{proof}

In particular $T_H$ can be read from a finite cellular
boundary matrix. The cokernel of
$\partial_2:C_2(Q_H;\Z)\to C_1(Q_H;\Z)$ maps onto the
free abelian group $\im\partial_1$ with kernel $H_1(Q_H)$.
Thus its nonunit nonzero Smith invariants give precisely
the invariant factors of $T_H$.

\section{Prescribing the jumps at several primes}\label{multi}

For a field $k$ put $\Delta_k(H)=\chi_\Q(H)-\chi_k(H)$
whenever both Euler characteristics are defined. Let
$\mathcal P$ be a nonempty finite set of primes. Assign
a positive integer $d_p$ to each $p\in\mathcal P$ and put
$d=\sum_{p\in\mathcal P}d_p$. Set $d_q=0$ for all other
primes $q$ and $d_0=0$. In this section
$S_p=\Z[1/p]$ and $D_p=S_p/\Z$.

\begin{theorem}\label{jumps}
There are residually finite groups $G$ and $J$, with $G$
a retract of $J$, satisfying the following conditions.
\begin{enumerate}
\item Over every field $k$, the group $G$ has cohomological
dimension two and a finite free resolution of length two.
The group $J$ is an orientable $\PD_4(k)$-group of type
$\FL(k)$. For $\ell=\operatorname{char} k$,
\[
        \Delta_k(G)=d_\ell,\qquad \Delta_k(J)=16d_\ell .
\]
\item Both groups have finitely generated free abelian first
homology. For some $s\ge0$ and $b\ge16d$,
\[
\begin{aligned}
 H_2(G;\Z)&\cong\Z^s\oplus\bigoplus_{p\in\mathcal P} S_p^{d_p},\\
 H_2(J;\Z)&\cong\Z^{b-16d}\oplus
                      \bigoplus_{p\in\mathcal P} S_p^{16d_p}.
\end{aligned}
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Index the $d$ copies of the construction by $\alpha$, with
$p_\alpha=p$ for exactly $d_p$ indices. Write
$G_\alpha=G_{p_\alpha}$ and take the corresponding covers
$X_\alpha\to V_\alpha$. By Proposition~\ref{realize} we may
choose the distinguished class $a_\alpha\in H_2(V_\alpha;\Z)$
with $a_\alpha\cdot a_\alpha=1$ in each block. The equivariant
form on $H_2(X_\alpha;\mathbb F_{p_\alpha})$ has a nonzero
scalar entry $\theta_\alpha$ in the basis used in Lemma~\ref{adjust}.

Form the free product $G=\mathop{*}_\alpha G_\alpha$. This
group is residually finite. Indeed, the nontrivial syllables
of a reduced word survive in suitable finite quotients of
the factors. The resulting free product of finite groups is
residually finite by the graph product theorem of Green
\cite{Green}. A wedge of classifying spaces for the factors
is a classifying space for $G$, since its universal cover
is a tree of contractible spaces. Hence in positive degrees
the homology of $G$ is the direct sum of that of the factors.
Corollary~\ref{nonfp} gives the assertions about $H_1(G;\Z)$
and $H_2(G;\Z)$.

Join the $V_\alpha$ by a boundary connected sum $V$.
Equivalently, join a central four-ball to each $V_\alpha$
by a single handle of index one. The epimorphisms on the blocks induce
$\pi_1(V)\to G$. Denote the associated connected cover by
$X\to V$. Its central balls are indexed by $g\in G$, and
the copies of $X_\alpha$ by the cosets $gG_\alpha$. For
each $\alpha$ a handle joins $g$ to $gG_\alpha$. This
incidence graph is a tree by the normal form for a free
product. The attaching regions of the handles are balls.
Mayer--Vietoris on finite subtrees, followed by passage
to the direct limit, gives for $i>0$ and any coefficient
ring $A$
\begin{equation}\label{multitree}
 H_i(X;A)\cong\bigoplus_\alpha
     AG\otimes_{AG_\alpha} H_i(X_\alpha;A).
\end{equation}
In particular $H_i(X;\Z)=0$ for $i>1$, and $H_1(X;\Z)$ is
the direct sum of the $\Z G\otimes_\Z D_{p_\alpha}$.

For a field $k$, choose for each $\alpha$ the $k$-acyclic
cover $Z$ or $X_0$ of Proposition~\ref{extra} according as
$\operatorname{char}k=p_\alpha$ or not. Join their finite
quotients to a central point by intervals. The cover
corresponding to the epimorphism onto $G$ is $k$-acyclic by
the same tree argument. Its augmented chains give the
required finite free resolution. Restriction to one factor
gives $\operatorname{cd}_kG\ge2$ by Corollary~\ref{dimensions}.
Counting cells yields
\[
     \chi_k(G)=1-d+\sum_\alpha\chi_k(G_\alpha),
\]
which proves the first formula for $\Delta_k$.

The handles of $V$ have index at most two, so $\partial X$
is connected as in Section~\ref{form}. Apply the construction
of Section~\ref{reflection} to this one boundary, obtaining
$J=W^+\rtimes G$, $N$ and $Q=N/J$. The projection onto $G$
splits and Lemma~\ref{separation} gives residual finiteness.
By \eqref{multitree} and \eqref{pieces},
\begin{equation}\label{multih1}
 H_1(N;\Z)\cong
   \bigoplus_{p\in\mathcal P}(\Z J\otimes_\Z D_p)^{16d_p},
 \qquad H_i(N;\Z)=0\quad(i>1).
\end{equation}
Over $k$ the only possible positive homology is
$H_2(N;k)\cong(kJ)^{16d_\ell}$. In each of the sixteen
fillings modulo $J$, only blocks with $p_\alpha=\ell$
contribute. Represent their cycles in the block interiors.
A translate can meet another cycle only in the same lifted
block. The stabilizer of this block is a conjugate of
$G_\alpha$, so the intersection numbers are the local ones.
Thus the equivariant intersection matrix is diagonal with
entries $\pm\theta_\alpha$, the signs coming from the
orientations of the fillings. The splitting of
Section~\ref{split} gives orientable duality, a finite
free resolution and $\chi_k(J)=\chi(Q)-16d_\ell$.

It remains to identify the integral extension. The proof of
Lemma~\ref{Hone} applies since $H_1(G;\Z)$ is free abelian
of finite rank. Thus $H_1(J;\Z)$ is also free abelian of
finite rank. Write $\kappa:Q\to BJ$ for the classifying map.
As in \eqref{extension}, the Cartan--Leray spectral sequence
and \eqref{multih1} give
\[
 0\longrightarrow H_2(Q;\Z)\xrightarrow{\kappa_*}
 H_2(J;\Z)\xrightarrow{\rho}
 \bigoplus_{p\in\mathcal P}D_p^{16d_p}\longrightarrow0 .
\]
Indeed the only term above the bottom row is in bidegree
$(0,1)$, and its image in $H_1(Q;\Z)$ is divisible and
finitely generated. The other edge maps are isomorphisms.
In particular $H_1(Q;\Z)$ is free abelian, and manifold
duality gives $H_2(Q;\Z)\cong\Z^b$ for $b=b_2(Q)$.

Index the $16d$ blocks in the quotient by $i$, and denote
the corresponding primes by $p_i$. Let $a_i$ be the image
of the distinguished class in the $i$-th block in $H_2(Q;\Z)$.
The local sequence \eqref{local} for this block gives a map
$\psi_i:S_{p_i}\to H_2(J;\Z)$ by inclusion of the corresponding
conjugate of $G_\alpha$. With the chosen coordinate on $S_{p_i}$
we have $\psi_i(1)=\kappa_*a_i$. Moreover $\rho\psi_i$
maps onto the $i$-th summand with kernel $\Z$. Indeed, by
\eqref{multitree} and \eqref{pieces} the map on coinvariants
of first homology of the covers is the coordinate inclusion.
The assertion follows by naturality of the differential
$d^2_{2,0}$.

The classes $a_i$ are mutually orthogonal and
$a_i\cdot a_i=\epsilon_i=\pm1$. Consequently
\[
             x\longmapsto\sum_i\epsilon_i(x\cdot a_i)a_i
\]
is an integral projection onto $\bigoplus_i\Z a_i$.
In particular $b\ge16d$. For $e_i$ the unit of the $i$-th
localized summand, the maps $\kappa_*$ and $\psi_i$ give
\[
 H_2(J;\Z)\cong
 \left(H_2(Q;\Z)\oplus\bigoplus_i S_{p_i}\right)
       \big/\langle(a_i,-e_i):1\le i\le16d\rangle_\Z .
\]
To see this, project first by $\rho$. The localized summands
cover its target, and a relation must have integral entries
in all these summands. Subtracting the displayed relations
then leaves a relation in the kernel of $\kappa_*$, which is
zero. The integral projection now gives the asserted direct
sum decomposition.
\end{proof}

\subsection{Coefficients and free resolutions}
For a nonzero commutative ring $A$ consider the condition
\begin{equation}\label{allstable}
 \text{for every }p\in\mathcal P\text{ there is }m_p\ge1
       \text{ such that }p^{m_p}A=p^{m_p+1}A .
\end{equation}
When this holds, refine the idempotent decompositions of
Theorem~\ref{rings} for all $p\in\mathcal P$. On each nonzero
factor all these primes are units, with at most one exception
which is nilpotent. Indeed powers of distinct primes are
coprime. Give the factor weight zero in the first case
and weight $d_p$ if $p$ is nilpotent.

\begin{proposition}\label{multiweights}
For either group of Theorem~\ref{jumps}, type $\FP_2(A)$
and type $\FP(A)$ are each equivalent to \eqref{allstable}.
For $J$ these conditions are also equivalent to orientable
$\PD_4(A)$ and to surjectivity of
\[
    u_A\frown - : H^2(J;A)\longrightarrow H_2(J;A),
         \qquad u_A=\kappa_*[Q]_A .
\]
For either group, type $\FL(A)$ holds precisely when
\eqref{allstable} holds and the nonzero factors all have
the same weight.
\end{proposition}

\begin{proof}
Write $H=G$ or $J$. As $H_1(H;\Z)$ is free abelian of finite
rank, the argument of Theorem~\ref{rings} shows that
$\FP_2(A)$ implies finite generation of $H_2(H;A)$ over $A$.
By Theorem~\ref{jumps} and universal coefficients, each
$A[1/p]$ is a direct summand. This gives \eqref{allstable}.
Surjectivity of the displayed cap product also implies finite
generation for $J$, since
$u_A\frown\alpha=\kappa_*([Q]_A\frown\kappa^*\alpha)$
and $H_2(Q;A)\cong A^b$.

Assume \eqref{allstable} and work over one nonzero factor
$R$ of weight $w$. The tree construction with the
$R$-acyclic models of Theorem~\ref{rings} gives a finite
free resolution for $G$. For $J$ the only possible
positive homology of $N$ is $(RJ)^{16w}$ in degree two.
If $w>0$, exactly one $p\in\mathcal P$ is nilpotent in $R$.
Reduction modulo $p$ gives the scalar extension to $R/pR$
of the invertible diagonal matrix over $\F$. Hence the intersection
matrix is invertible over $RJ$, since $pRJ$ is nilpotent.
The same splitting as in Theorem~\ref{rings} gives a finite
free resolution and orientable duality over $R$. As in
Corollary~\ref{ringcap}, the images of the filling cycles
span a nonsingular summand of $H_2(Q;R)$ and $\kappa_*$
identifies its orthogonal complement with $H_2(J;R)$.
Thus the cap product is an isomorphism. Taking the finite
product of these resolutions gives finite projective
resolutions over $A$ and preserves the duality and cap
product assertions.

Any finite free resolution over $AH$ remains a resolution
after passage to any residue field, since it splits over
$A$ as an augmented complex. Its alternating sum of ranks
is therefore the same on all factors. Theorem~\ref{jumps}
forces their weights to agree. Conversely, for equal weights
the finite free resolutions on the factors have equal
alternating sums of ranks. Pad them by zeros to a common
length. Starting in the top degree and proceeding down
to degree one, add copies of the identity complex in
degrees $j,j-1$ until the ranks in degree $j$ agree.
Equality of the alternating sums gives equality in degree
zero as well. Taking products now gives a finite free
resolution over $AH$.
\end{proof}

\begin{example}
For $\mathcal P=\{2,3\}$ and $(d_2,d_3)=(1,2)$ the jumps
for $J$ are $16$ and $32$. Over $\Z/6\Z$ this group is
an orientable $\PD_4$-group but fails to be of type $\FL$.
Taking $(d_2,d_3)=(1,1)$ gives both properties over the
same ring.
\end{example}

\subsection{The sign of the jump}
The first formula in Theorem~\ref{jumps} realizes every
nonzero finitely supported sequence of nonnegative integers.
The sign restriction follows from the dimension bound.

\begin{proposition}\label{signjump}
Suppose $H$ is of type $\FP(k)$ and
$\operatorname{cd}_kH\le2$ over every field $k$.
For $L=H_2(H;\Z)$ and every prime $p$,
\[
       \Delta_{\F}(H)=\rank_\Z L-\dim_{\F} L/pL\ge0 .
\]
Every finitely supported integer sequence occurs as
$(\Delta_{\F}(H))_p$ for a residually finite group $H$
admitting finite free resolutions of length at most three
over every field.
\end{proposition}

\begin{proof}
The vanishing of $H_3(H;\F)$ for every prime implies that
$L$ is torsion-free. The group $H$ is finitely generated
since it is of type $\FP_1(\Q)$, so $H_1(H;\Z)$ is finitely
generated. Each cyclic summand of its $p$-primary torsion
contributes one dimension in each of degrees one and two
over $\F$ by universal coefficients. These contributions
cancel, giving the equality. Lifts of independent vectors
in $L/pL$ are independent over $\Q$ in $L\otimes_\Z\Q$.
Indeed, an integral relation could be divided by the largest
common power of $p$ in its coefficients, by torsion-freeness,
and would give a nontrivial relation modulo $p$.

Use $G_p$ for a positive unit at $p$ and $G_p\times F_2$
for a negative unit, where $F_2$ is free of rank two.
Tensoring with the cellular resolution of $F_2$ increases
the length by one and multiplies the Euler characteristic
by $-1$. Form the free product with the required multiplicities.
The preceding tree argument applies to the products as well,
using the product of each acyclic cover with the Cayley tree
of $F_2$. The jumps add and residual finiteness is preserved.
The zero sequence is realized by $\Z^2$.
\end{proof}

\subsection{The sign in even dimension}
The examples in Theorem~\ref{jumps} have positive jumps at
the chosen primes. The following restriction applies to groups
outside the construction as well.

\begin{proposition}\label{evensign}
Let $m\ge1$ and let $H$ be an orientable $\PD_{2m}$-group
over both $\Q$ and $\F$, of type $\FP_{m-1}(\Z)$.
If $p$ is odd, if $H$ has type $\FL(\Q)$, or if the torsion
subgroup of $H_{\rm ab}$ has odd order, then
\[
                      (-1)^m\Delta_{\F}(H)\ge0 .
\]
The same conclusion holds if $m=2$ and $\chi_\Q(H)\ge0$.
For $p=2$ there is always a normal subgroup $K$ of index
at most two in $H$ for which $(-1)^m\Delta_{\mathbb F_2}(K)\ge0$.
\end{proposition}

\begin{proof}
Put $l=2m$ and $A_s=\Z/p^s\Z$. First we lift the orientation
character. Over $A_sH$ there is a length $l$ resolution of
$A_s$ by finitely generated projectives. Indeed, start with
a finite free module mapping onto $A_s$ and continue taking
finite free covers of the successive kernels. The exact
sequences split over $A_s$ by induction. The kernels reduced
modulo $p$ are finitely generated by Schanuel's lemma over
$\F H$, so lifts of generators suffice by nilpotence of $p$.
The $l$th syzygy is projective modulo $p$. To see this one
may shorten a finite projective resolution over $\F H$ to
length $l$ by splitting the last dual differential whenever
its cokernel is zero. Lift an idempotent for this reduced
syzygy through the nilpotent ideal $pA_sH$ and map its image
to the syzygy, lifting the isomorphism modulo $p$. The map
is onto by nilpotence. It splits over $A_s$, so its kernel
is zero modulo $p$ and hence zero.

Filter $A_s H$ by powers of $p$. Field duality shows that
$H^i(H;A_s H)$ vanishes for $i\ne l$ and that the top group
$D_s$ has order $p^s$. The top cokernel commutes with
reduction, since the resolution is finite projective and
split over $A_s$. Thus $D_s/pD_s\cong\F$ and
$D_{s+1}/p^sD_{s+1}\cong D_s$. The groups $D_s$ are free of
rank one over $A_s$, with right actions given by the
reductions of a character $\rho:H\to 1+p\Z_p$.

For a character $\lambda:H\to 1+p\Z_p$ let $A_s(\lambda)$
be the left module with this character modulo $p^s$. Then
\begin{equation}\label{twistsign}
 |H^i(H;A_s(\lambda))|
       =|H^{l-i}(H;A_s(\rho\lambda^{-1}))| .
\end{equation}
In fact the reversed dual of the resolution resolves $D_s$
on the right. Tensoring with $A_s(\lambda)$ computes
homology with character $\rho^{-1}\lambda$. Taking the
Pontryagin dual of this finite chain complex inverts that
character and preserves the orders of homology groups.

For the discrete group $H$ put
\[
 a_i(\lambda)=\rank_{\Z_p}H^i(H;\Z_p(\lambda)),\qquad
 b_i(\lambda)=\dim_{\Q_p}H^i(H;\Q_p(\lambda)).
\]
The $\Z_p$-module $H^i(H;\Z_p(\lambda))$ is the inverse
limit of the finite groups on the left of \eqref{twistsign}.
Indeed the maps of bar cochains are onto, and an inverse
sequence of finite groups has vanishing $\varprojlim^1$.
This compact module is finitely generated over $\Z_p$.
Its reduction modulo $p$ embeds in $H^i(H;\F)$, and lifts
of a set of generators modulo $p$ generate a compact submodule with $p$-divisible quotient.
Such a quotient of a profinite abelian pro-$p$ group is zero.
The coefficient sequence for $p^s$ now gives
\[
             \log_p|H^i(H;A_s(\lambda))|=s a_i(\lambda)+O(1).
\]
The error is bounded by the torsion in the two successive
degrees. Applying \eqref{twistsign} and using the $s$ trivial
$\F$-factors of $A_s(\lambda)$ gives
\[
 a_i(\lambda)=a_{l-i}(\rho\lambda^{-1}),\qquad
 \sum_i(-1)^i a_i(\lambda)=\chi_{\F}(H).
\]
Here the alternating sum for trivial field coefficients agrees
in homology and cohomology. Rational duality gives
$b_i(\lambda)=b_{l-i}(\lambda^{-1})$.

Take a projective $\Z H$-resolution $P$ finite through
degree $m-1$. The comparison
\[
 \Hom_{\Z H}(P_i,\Z_p(\lambda))\otimes_{\Z_p}\Q_p
       \longrightarrow \Hom_{\Z H}(P_i,\Q_p(\lambda))
\]
is injective in every degree, since $\Z_p(\lambda)$ embeds in
$\Q_p(\lambda)$ and localization is exact. For $i<m$ a single power of
$p$ clears the denominators of the values on a finite
generating set of $P_i$, so the map is also onto.
In degree $m$ the coboundaries therefore coincide, as
their primitives have degree $m-1$. Flatness of $\Q_p$ over
$\Z_p$ now gives
\[
 a_i(\lambda)=b_i(\lambda)\quad(i<m),\qquad
 a_m(\lambda)\le b_m(\lambda).
\]
Put
\[
 B(\lambda)=\sum_i(-1)^i b_i(\lambda),\qquad
 F(\mu)=(-1)^m\sum_{i<m}(-1)^i b_i(\mu).
\]
For $\lambda=\mu^{-1}$ the two dualities give
\begin{equation}\label{jumptwist}
 (-1)^m\big(B(\lambda)-\chi_{\F}(H)\big)
 = b_m(\lambda)-a_m(\lambda)+F(\mu)-F(\rho\mu).
\end{equation}
Choose $\mu$ maximizing $F$ on $\langle\rho\rangle$.
This is possible since the dimensions are bounded by the
sizes of fixed finite rational projectives.

If $H$ is of type $\FL(\Q)$, then $B(\lambda)=\chi_\Q(H)$
by counting free ranks. Otherwise $B$ is constant on
characters having the same restriction to the torsion of
$H_{\rm ab}$. Indeed $H$ is finitely generated by rational
finiteness. Fixing this restriction sends the idempotents of
the rational resolution to idempotents over a Laurent
polynomial ring over $\Q_p$ on the free part of $H_{\rm ab}$.
Their ranks are constant on its connected spectrum. If $p$
is odd then $1+p\Z_p$ is torsion-free, and if $p=2$ its
torsion is $\{1,-1\}$. Under either remaining hypothesis
$\rho$ kills the torsion of $H_{\rm ab}$, proving the first
assertion by \eqref{jumptwist}.

Suppose next that $m=2$. If $\rho=1$, take $\mu=1$ in
\eqref{jumptwist}. If $\rho\ne1$, then $a_4(1)=a_0(\rho)=0$.
Hence the image of $H^2(H;\Z_p)\otimes_{\Z_p}\Q_p$ in
$H^2(H;\Q_p)$ is totally isotropic, since products factor
through the rationalization of $H^4(H;\Z_p)$. The rational
cup pairing is nonsingular. Thus $2a_2(1)\le b_2(1)$, and
\eqref{jumptwist} with $\mu=1$ gives
\[
 \Delta_{\F}(H)\ge \tfrac12 b_2(1)+1-b_1(1)+b_1(\rho)
                   =\tfrac12\chi_\Q(H)+b_1(\rho).
\]
This proves the assertion in dimension four.

For $p=2$ write $\rho=\epsilon\rho_0$ with
$\epsilon:H\to\{1,-1\}$ and $\rho_0:H\to1+4\Z_2$.
If $\epsilon=1$, take $K=H$ by constancy of $B$ on $\langle\rho\rangle$.
Otherwise put $K=\ker\epsilon$. For a maximizing $\mu$ add
\eqref{jumptwist} for $\mu$ and $\rho\mu$. The two rational Euler characteristics sum to
$B(1)+B(\epsilon)=\chi_\Q(K)$ by constancy on each component
and Shapiro's lemma. In characteristic two the permutation
module on $H/K$ has two trivial composition factors, giving
$\chi_{\mathbb F_2}(K)=2\chi_{\mathbb F_2}(H)$. The terms in
$F$ give $F(\mu)-F(\rho^2\mu)\ge0$ and both middle differences
are nonnegative. This proves the assertion.
\end{proof}

In dimension four $\FP_1(\Z)$ is automatic. In Theorem~\ref{jumps},
$J$ and its finite-index subgroups have type $\FL(\Q)$, so the
inequality holds at every prime. In general the character
argument at $2$ does not identify $B(1)$ with $B(\epsilon)$.

\subsection{Higher even dimensions}
The jumps also persist in higher even dimensions.
For closed orientable surfaces of genera $g_1,\ldots,g_s\ge2$,
take the direct product of $J$ with their fundamental groups.
Tensoring the finite free resolutions and their duals as in
Corollary~\ref{higher} gives orientable duality in dimension
$4+2s$ over every field. The jump at $p$ becomes
$16d_p\prod_i(2-2g_i)$, and the retraction onto $J$
preserves the integral obstruction. In odd dimensions
duality forces the Euler characteristic to vanish.

\section{The obstruction in group-ring cohomology}\label{obstruction}

Here $J$ denotes either $J_p$ or a group of
Theorem~\ref{jumps}. Take $d_p=1$ and $\mathcal P=\{p\}$
in the first case. Let $H\le J$ have finite index $h$,
put $R=\Z H$ and $m_p=16h d_p$. For an abelian group $E$
write $T=E\otimes_\Z R$ with the two regular actions on
the second factor. We use the notation
\[
           \widehat T_p=\varprojlim_j T/p^jT,\qquad
           T[1/p]=\Z[1/p]\otimes_\Z T .
\]
In this section $D_p=\Z[1/p]/\Z$.

\begin{theorem}\label{groupcoh}
We have $\operatorname{cd}_\Z H=4$. For torsion-free $E$
there are isomorphisms of right $R$-modules
\[
 H^i(H;T)\cong
 \begin{cases}
   \displaystyle\bigoplus_{p\in\mathcal P}
       \big(\widehat T_p[1/p]\big)^{m_p} & i=3,\\
   E & i=4,\\
   0 & i\ne3,4 ,
 \end{cases}
\]
where $H$ acts trivially on $E$. For any nonzero commutative
ring $A$ the following conditions are equivalent.
\begin{enumerate}
\item $H$ is an orientable $\PD_4(A)$-group.
\item $H^3(H;AH)=0$.
\item For every $p\in\mathcal P$, $p^jA=p^{j+1}A$ for some
$j\ge1$ depending on $p$.
\end{enumerate}
\end{theorem}

For $E=\Z$, an element of $\widehat R_p$ is a family of
$p$-adic coefficients on $H$ with finite support modulo
each $p^j$. These finite supports may grow with $j$.
In $\Z_p H$ the support itself must be finite. For instance,
if $g_0,g_1,\ldots$ are distinct elements of $H$, then
$\sum_{i\ge0}p^ig_i$ belongs to $\widehat R_p$ but not to
$\Z_p H$.

\begin{proof}
Put $C=C_*(N;\Z)$. By restriction of \eqref{multih1}, or
by \eqref{pieces} in the single-prime case, the only
positive homology of $C$ is
\[
            M=H_1(N;\Z)=
            \bigoplus_{p\in\mathcal P}(R\otimes_\Z D_p)^{m_p}.
\]
It has projective dimension at most one over $R$, by
induction of free abelian resolutions. For any left
$R$-module $T$ there is an exact sequence
\begin{equation}\label{obseq}
 H^i(H;T)\longrightarrow H^i\Hom_R(C,T)
 \longrightarrow\Ext_R^{i-1}(M,T)
 \longrightarrow H^{i+1}(H;T).
\end{equation}
Indeed, place a projective resolution of $M$ in degrees
two and one and map it to $C$, lifting the identity on
first homology. The lifts exist by projectivity, first
to cycles and then along the boundary map. The mapping
cone is a projective resolution of $\Z$ of length four.
Taking the dual exact sequence gives \eqref{obseq}.

For $T=E\otimes_\Z R$, the middle cohomology term
$H^i\Hom_R(C,T)$ is $H_{4-i}(N;E)$ with the right action
given by inversion, by the compact support description
and manifold duality. In particular $H^4(H;T)=E$ by
\eqref{obseq}, proving the dimension assertion. For
torsion-free $E$, flatness gives $H_2(N;E)=0$ and the
only other possible nonzero term is $H_1(N;E)=M\otimes_\Z E$.
Induction and restriction give
\[
 \Hom_R(M,T)=0,\qquad
 \Ext_R^1(M,T)\cong
             \bigoplus_{p\in\mathcal P}(\widehat T_p)^{m_p}.
\]
Indeed, $D_p$ is the direct limit of $\Z/p^j\Z$ under
multiplication by $p$. Present this limit as the cokernel
of one minus the shift on the direct sum of these groups.
The shift difference is injective, and
$\Hom_\Z(\Z/p^j\Z,T)=0$ for every $j$. Taking $\Ext^1_\Z(-,T)$ therefore gives the inverse
limit of $T/p^jT$ under reduction. Thus the groups below
degree three vanish and there is an exact sequence
\[
 0\longrightarrow\bigoplus_{p\in\mathcal P}
 (\widehat T_p)^{m_p}\longrightarrow H^3(H;T)
       \longrightarrow (M\otimes_\Z E)^{\mathrm{op}}\longrightarrow0 .
\]

For each prime $\ell$, $T/\ell T$ is a direct sum of copies
of $\mathbb F_\ell H$. Cohomology in degrees two and three
vanishes on this module by field duality and the finite
free resolution over $\mathbb F_\ell H$. Thus multiplication
by $\ell$ on $H^3(H;T)$ is bijective by the coefficient
sequence. Rationalizing the last display kills its torsion
quotient. Every prime other than $p$ already acts invertibly
on $\widehat T_p$, so rationalization of this term just
inverts $p$. This proves the formula.

For arbitrary $A$, including rings with additive torsion,
\eqref{obseq} still gives a surjection
\[
 H^3(H;AH)\longrightarrow H_1(N;A)^{\mathrm{op}},\qquad
 H_1(N;A)\cong\bigoplus_{p\in\mathcal P}
    \big(R\otimes_\Z\coker(A\to A[1/p])\big)^{m_p}.
\]
Thus \textup{(ii)} implies that every indicated localization
is generated by one as an $A$-module, giving \textup{(iii)}.
Conversely \textup{(iii)} gives duality for $J$ by
Theorem~\ref{rings} or Proposition~\ref{multiweights},
and restriction and finite-index Shapiro give \textup{(i)}.
The implication from \textup{(i)} to \textup{(ii)} is
part of the definition.
\end{proof}

\subsection{Cap product and finite generation}
Let $Q_H=N/H$ and let $\kappa_H:Q_H\to BH$ classify the
covering. For both constructions of $J$ we have
\begin{equation}\label{edgesall}
 0\longrightarrow H_2(Q_H;\Z)\xrightarrow{(\kappa_H)_*}
 H_2(H;\Z)\longrightarrow\bigoplus_{p\in\mathcal P}
                       D_p^{m_p}\longrightarrow0 .
\end{equation}
Put $M=H_1(N;\Z)$. By Shapiro's lemma the only nonzero
term above the bottom row on the Cartan--Leray $E^2$-page
is $H_0(H;M)$. Its map to the finitely generated group
$H_1(Q_H;\Z)$ vanishes by divisibility. This gives
\eqref{edgesall} and isomorphisms in all other degrees.

The torsion subgroups in degree two also agree. For each
$p\in\mathcal P$ and $j\ge1$ put $R_j=\Z/p^j\Z$. Restrict
the splitting over $R_j$ of Theorem~\ref{rings} or
Proposition~\ref{multiweights} to $H$ and take coinvariants.
Only the blocks at $p$ contribute to the removed summand,
which lies in degree two. Hence
$H_3(Q_H;R_j)\cong H_3(H;R_j)$. Comparing orders in the
universal coefficient sequences as in the proof of
Theorem~\ref{finiteJ} gives
\[
           H_2(Q_H;\Z)[p^j]=H_2(H;\Z)[p^j]
\]
under \eqref{edgesall}. The quotient in that sequence
excludes new torsion at the other primes. This argument
does not require a simultaneous splitting of the localized
summands in an arbitrary finite cover.

\begin{corollary}\label{finitecap}
Put $u_{H,A}=(\kappa_H)_*[Q_H]_A$. The conditions of
Theorem~\ref{groupcoh} are equivalent to surjectivity, and
also to bijectivity, of the cap product
\[
 u_{H,A}\frown - :H^2(H;A)\longrightarrow H_2(H;A).
\]
\end{corollary}

\begin{proof}
In the natural universal coefficient sequences for
$H_2(-;A)$, the map between the $\Tor$ terms is an
isomorphism by the integral isomorphism in degree one.
The snake lemma and right exactness of tensor product
applied to \eqref{edgesall} therefore give
\begin{equation}\label{cokcover}
 \coker\big(H_2(Q_H;A)\to H_2(H;A)\big)
    \cong\bigoplus_{p\in\mathcal P}
                   \coker(A\to A[1/p])^{m_p}.
\end{equation}
Surjectivity of the cap product forces this cokernel to
vanish by naturality, giving condition \textup{(iii)}.

Conversely, under \textup{(iii)} Theorem~\ref{groupcoh}
gives orientable duality over $A$. The edge isomorphisms
in degrees four and three give $H_4(H;\Z)=\Z(\kappa_H)_*[Q_H]$
and $H_3(H;\Z)\cong H_3(Q_H;\Z)$, which is free abelian
by manifold duality. Hence universal coefficients identify
$u_{H,A}$ with a generator of $H_4(H;A)\cong A$. Cap product
with this generator gives the duality isomorphisms
\cite{BE,Br}.
\end{proof}

For the analogue of Corollary~\ref{ringcap} write
$A[n]=\{a\in A:na=0\}$.

\begin{corollary}\label{fgcover}
Put $T_H=\tors H_1(H;\Z)$. Then $H_2(H;A)$ is finitely
generated over $A$ if and only if $H$ is an orientable
$\PD_4(A)$-group and $\Tor_1^\Z(T_H,A)$ is finitely
generated over $A$. The latter condition holds automatically
when $A$ is Noetherian.
\end{corollary}

\begin{proof}
Write $T_H\cong\bigoplus_{i=1}^t\Z/n_i\Z$. Then
$\Tor_1^\Z(T_H,A)\cong\bigoplus_i A[n_i]$ is a finite sum
of ideals. If $H_2(H;A)$ is finitely generated, so is each cokernel
on the right of \eqref{cokcover}. Lifts of generators
together with $1$ generate $A[1/p]$ over $A$. By the ring
calculation in Theorem~\ref{rings} and Theorem~\ref{groupcoh}
we have duality. Universal coefficients give a surjection
\[
 H_2(H;A)\longrightarrow\Tor_1^\Z(H_1(H;\Z),A)
                         \cong\bigoplus_i A[n_i] ,
\]
proving the remaining assertion.

Conversely, duality makes the cokernel in \eqref{cokcover}
zero. The group $H_2(Q_H;\Z)$ is finitely generated, and
the $\Tor$ term for $Q_H$ is again $\bigoplus_i A[n_i]$.
Thus $H_2(Q_H;A)$ and its quotient $H_2(H;A)$ are finitely
generated over $A$.
\end{proof}

\begin{example}\label{squarezero}
For $\mathcal P=\{p\}$ and $d_p=1$, Theorem~\ref{torsionlist}
gives $J$ and an index-two subgroup $H$ with
$\tors H_1(H;\Z)\cong\Z/p\Z$. For an infinite-dimensional
$\F$-vector space $V$ put
\[
 A=(\Z/p^2\Z)\oplus V,\qquad
 (a,v)(b,w)=(ab,\bar a w+\bar b v),
\]
where bars denote reduction modulo $p$. This ring has
identity $(1,0)$ and $p^2=0$, so $H$ has orientable duality
over $A$. But $A[p]=p(\Z/p^2\Z)\oplus V$ is a square-zero
ideal on which $A$ acts through $\F$. Thus neither $A[p]$
nor $H_2(H;A)$ is finitely generated over $A$.
\end{example}

\subsection{Cap products with local coefficients}
Put $u=(\kappa_H)_*[Q_H]\in H_4(H;\Z)$. For a left
$R$-module $U$ and $j=0,1$ write
\[
 c_i=u\frown -:H^i(H;U)\longrightarrow H_{4-i}(H;U),\qquad
 E_j(U)=\bigoplus_{p\in\mathcal P}
       \big(\Ext^j_\Z(D_p,U)[1/p]\big)^{m_p}.
\]
The groups $E_j(U)$ depend only on the underlying abelian
group. The maps in the following sequence also involve
the action of $H$.

\begin{proposition}\label{localcap}
The maps $c_0$ and $c_4$ are isomorphisms. In the remaining
degrees there is an exact sequence, natural in $U$,
\[
\begin{aligned}
 0\longrightarrow H^1(H;U)&\xrightarrow{c_1}H_3(H;U)
   \longrightarrow E_0(U)\longrightarrow H^2(H;U)\\
 &\xrightarrow{c_2}H_2(H;U)\longrightarrow E_1(U)
   \longrightarrow H^3(H;U)\xrightarrow{c_3}H_1(H;U)
   \longrightarrow0 .
\end{aligned}
\]
\end{proposition}

\begin{proof}
Use the complexes in the proof of Theorem~\ref{groupcoh}.
Write $L$ for the projective resolution of $M=H_1(N;\Z)$
in degrees two and one, $P$ for the cone of $L\to C$ and
$j:C\to P$ for the inclusion. The map $j$ lifts the
augmentation and hence represents the classifying map up
to chain homotopy. By naturality the composite
\[
 \Hom_R(P,U)\xrightarrow{j^*}\Hom_R(C,U)
 \xrightarrow{[Q_H]\frown -} C^{\mathrm{op}}_{4-*}\otimes_R U
 \xrightarrow{j_*}P^{\mathrm{op}}_{4-*}\otimes_R U
\]
induces $c_i$ in degree $i$. Here $\mathrm{op}$ changes sides
by inversion. The middle arrow is a quasi-isomorphism by
manifold duality with local coefficients. Take the cochain
cone $D(U)$ of the composite, with the source shifted so
that its term of degree $i+1$ occurs in degree $i$.
Projectivity of the chain modules makes $D(-)$ exact on
short exact sequences of coefficients.

If $\ell U=0$ for a prime $\ell$, then $D(U)$ is acyclic.
Indeed, $\kappa_H$ induces integral homology isomorphisms
in degrees four and three, and $H_3(Q_H;\Z)$ is free by
manifold duality. Thus $u$ reduces to a generator of
$H_4(H;\mathbb F_\ell)$ by universal coefficients. The cap
product theorem for orientable duality groups \cite{BE,Br}
applies over $\mathbb F_\ell$ with the arbitrary
$\mathbb F_\ell H$-module $U$. If $U$ is torsion-free over
$\Z$, the sequence for multiplication by $\ell$ now shows
that $\ell$ acts bijectively on every $H^i D(U)$. For general
$U$ take a surjection onto $U$ from a free $R$-module.
Both the free module and its kernel are torsion-free over
$\Z$, so the long exact sequence gives the same conclusion.
Hence $H^i D(U)$ is uniquely divisible.

To check the shifts, write $P_i=C_i\oplus L_{i-1}$.
The map $j^*$ is onto in each degree, with kernel
$\Hom_R(L,U)[-1]$, where $X[-1]^i=X^{i-1}$.
Its cochain cone is quasi-isomorphic to this kernel
shifted by $[1]$, hence to $\Hom_R(L,U)$. After reversing
degrees, $j_*$ is a split injection in each degree, so
its cone is quasi-isomorphic to its cokernel, whose term
in degree $i$ is $L^{\mathrm{op}}_{3-i}\otimes_R U$.
The cohomology in degrees one and two consists of sums
of $\Tor_1^\Z(D_p,U)$ and $D_p\otimes_\Z U$, respectively,
and vanishes elsewhere. Both groups are torsion.
Thus the last two arrows of the composite become
quasi-isomorphisms after rationalization. Since the
cohomology of $D(U)$ is already uniquely divisible,
we obtain
\[
 H^iD(U)\cong H^i\Hom_R(L,U)\otimes_\Z\Q
          \cong\Ext_R^{i-1}(M,U)\otimes_\Z\Q .
\]
Here $\Hom$ must be applied before rationalizing, since the
terms of $L$ need not be finitely generated.
By adjunction and the decomposition of $M$, the last group
is $E_{i-1}(U)$ for $i=1,2$ and zero otherwise. Indeed all
primes other than $p$ act invertibly on $D_p$. The cone
sequence proves the assertion.
\end{proof}

For instance, take $J=J_p$ and $U=R$. Then $c_2$ is
surjective since $H_2(H;R)=0$ by Shapiro's lemma. Yet
$E_1(R)\cong(\widehat R_p[1/p])^{16h}\ne0$. In this case
the next map $E_1(R)\to H^3(H;R)$ is an isomorphism.

\begin{corollary}\label{localcriterion}
All the maps $c_i$ are isomorphisms if and only if there is
a decomposition into $R$-submodules
\[
 U=U_0\oplus\bigoplus_{p\in\mathcal P} U_p,\qquad
 p:U_0\xrightarrow{\ \sim\ }U_0,\qquad p^{a_p}U_p=0
       \quad(p\in\mathcal P)
\]
for some positive integers $a_p$.
\end{corollary}

\begin{proof}
By Proposition~\ref{localcap} the condition is
$E_0(U)=E_1(U)=0$. Fix $p\in\mathcal P$. Multiplication
by $p$ on $\Hom_\Z(D_p,U)$ is injective since $pD_p=D_p$.
Every proper subgroup of $D_p$ is finite cyclic, so the
image of a nonzero map from $D_p$ is isomorphic to $D_p$.
Thus the $p$-summand in $E_0(U)$ vanishes precisely when
$U$ contains no copy of $D_p$.

We claim that $\Ext^1_\Z(D_p,U)[1/p]=0$ if and only if the
chain $p^jU$ stabilizes. If $B=p^aU=p^{a+1}U$, every
abelian extension of $D_p$ by $B$ splits. Indeed, lift
$p^{-i}+\Z$ successively to elements $x_i$, using $pB=B$
to arrange $px_1=0$ and $px_{i+1}=x_i$. These relations
give a section. Now $\Ext^1_\Z(D_p,B)=0$ and $p^a(U/B)=0$,
which give the required vanishing.

Conversely, the direct limit presentation in the proof of
Theorem~\ref{groupcoh} gives a surjection
\[
             \Ext^1_\Z(D_p,U)\longrightarrow
                           \varprojlim_k U/p^kU .
\]
Indeed the inverse limit is the kernel of one minus the
shift on $\prod_k\Ext^1_\Z(\Z/p^k\Z,U)$. For general $U$
the preceding $\Hom$ terms need not vanish, so we use only
surjectivity. If the chain does not stabilize, construct
a compatible family starting
with the zero class modulo $p^0U$. At step $i\ge0$ let $y$
represent the class last chosen, say modulo $p^kU$. We may
arrange $p^iy\notin p^{k+i+1}U$. If this fails, replace $y$
by $y+p^kv$ with $p^{k+i}v\notin p^{k+i+1}U$. Record the
new class modulo $p^{k+i+1}U$. The exponents tend to infinity
and the resulting limit element is killed by no power of
$p$. This proves the claim.

If both summands vanish, $p$ acts bijectively on $B=p^aU$.
Indeed a nonzero element of order $p$ in $B$ would give
a copy of $D_p$ by successive division. Thus
$U=B\oplus U[p^a]$, since for each $x\in U$ there is a
unique $b\in B$ with $p^ab=p^ax$. Both subgroups are
characteristic. Repeating on the first summand for the
remaining primes gives the asserted decomposition. Conversely,
on such a direct sum every chain $p^jU$ stabilizes and there
is no copy of $D_p$ for $p\in\mathcal P$.
\end{proof}

\subsection{Induced coefficients and completion}
\begin{corollary}\label{torscoef}
Let $E$ be any abelian group and $T=E\otimes_\Z R$. Then
$H^4(H;T)\cong E$ with trivial action. The only other
possible nonzero groups are
\[
        H^2(H;T)\cong E_0(T),\qquad H^3(H;T)\cong E_1(T).
\]
Both are uniquely divisible.
\end{corollary}

\begin{proof}
By Shapiro's lemma $H_i(H;T)=0$ for $i>0$ and
$H_0(H;T)=E$. Apply Proposition~\ref{localcap}. Naturality
gives the right $R$-actions.
\end{proof}

\begin{proposition}\label{additive}
For $T$ as above, $H^2(H;T)=0$ if and only if $E$ contains
no copy of $D_p$ for any $p\in\mathcal P$. Also
$H^3(H;T)=0$ if and only if for each $p\in\mathcal P$
there is a $j\ge1$ with $p^jE=p^{j+1}E$.
\end{proposition}

\begin{proof}
Apply the two vanishing tests in the proof of
Corollary~\ref{localcriterion} to $T=\bigoplus_{g\in H}E$.
A nonzero map $D_p\to T$ has a nonzero coordinate, and
$p^jT=p^{j+1}T$ holds exactly when $p^jE=p^{j+1}E$.
\end{proof}

When $\mathcal P=\{p\}$, taking $E=D_p$ gives
$H^2(H;T)\ne0$ and $H^3(H;T)=0$. Taking $E=\Z$ gives
$H^2(H;T)=0$ and $H^3(H;T)\ne0$.

For comparison, suppose $H$ has index $h$ in $J_p$. Put
$W=\widehat R_p$ and $T=\Z_p\otimes_\Z R$. Then $T\subseteq W$
and
\[
 H^2(H;W)=H^3(H;W)=0,\qquad
 H_2(H;W)\cong H^3(H;T)\cong(W[1/p])^{16h}\ne0 .
\]
Indeed $T/p^jT=R/p^jR$, so the formula for $H^3(H;T)$ follows from
Theorem~\ref{groupcoh}. For the vanishings use
\[
 0\to W\to\prod_{j\ge1}R/p^jR
       \xrightarrow{\,1-\mathrm{shift}\,}
       \prod_{j\ge1}R/p^jR\to0 .
\]
The reduction maps are surjective, giving exactness by
recursion. Cohomology commutes with products and vanishes
in degrees one through three at each finite level by
Theorem~\ref{rings}. Now $W$ is torsion-free and
$W/p^jW=R/p^jR$, as one sees by dividing coefficients
by $p^j$ in the kernel of reduction. Hence
$\Ext^1_\Z(D_p,W)\cong W$ and Proposition~\ref{localcap}
gives the formula for $H_2(H;W)$. In particular the middle cap product
for $W$ fails to be surjective. We also obtain
$H^2(H;W/T)\cong H^3(H;T)$ and
$H^3(H;R)\otimes_\Z\Q\ne0$ whereas $H^3(H;\Q H)=0$.

\section{The integral cup product in degree two}\label{cup}

We return to the construction for a single prime $p$. We allow
all the choices of framed attaching circles for which the
equivariant self-intersection in characteristic $p$ is a
nonzero scalar. Recall that $a\in H_2(V;\Z)$ is primitive,
$c=a\cdot a$ is prime to $p$, and $d$ is the positive
generator of the ideal of all $a\cdot x$ with $x\in H_2(V;\Z)$.
In particular $d$ divides $|c|$. Put $u=\kappa_*[Q]$ and let
\[
 B_J(\alpha,\beta)=\langle\alpha\smile\beta,u\rangle
       \qquad(\alpha,\beta\in H^2(J;\Z)).
\]
Write $B_J^\sharp$ for the map to the dual lattice induced by
$B_J$. Replacing $u$ by $-u$ does not change its Smith invariants.

\subsection{Integral cohomology and a model for multiplication}
For the single-prime group $J_p$ we first record the
additive calculation. All coefficients in this section
are integral unless indicated otherwise.
By Proposition~\ref{integral} and universal coefficients,
\[
 H^i(J_p;\Z)\cong
 \begin{cases}
  \Z&i=0,4,\\
  \Z^{b_1}&i=1,\\
  \Z^r&i=2,\\
  \Z^{b_1}\oplus(\Z_p/\Z)^{16}&i=3,\\
  0&i>4.
 \end{cases}
\]
Indeed $\Hom_\Z(S,\Z)=0$ and
$\Ext^1_\Z(S,\Z)=\Z_p/\Z$. For the latter equality apply
$\Hom_\Z(-,\Z)$ to $0\to\Z\to S\to D_p\to0$.
Under $\Ext^1_\Z(D_p,\Z)=\Z_p$, the connecting map sends
$1$ to the compatible system of residue classes of $1$,
by restriction to the cyclic subgroups of $D_p$.

Here is a description of the ring using just $Q$ and the
classifying maps of the fillings. This also specifies
products involving degrees one and three. We give explicit
invariant factors for the middle pairing below.

\begin{proposition}\label{ringmodel}
Let $J$ be as in Theorem~\ref{main} or Theorem~\ref{jumps},
and let $H\le J$ have finite index. Take one $w$ in each
$H$-orbit on $\calV$ and put $H_w=H\cap G_w$, $V_w=X_w/H_w$.
The double mapping cylinder of
\[
        Q_H=N/H\ \longleftarrow\ \coprod_{[w]}V_w\
                      \longrightarrow\ \coprod_{[w]}BH_w
\]
is a model for $BH$. The arrows are the inclusions and the
classifying maps of the coverings $X_w\to V_w$. The equivalence
to $BH$ can be chosen to restrict, up to homotopy, to $\kappa_H$
on $Q_H$ and to the maps induced by $H_w\hookrightarrow H$
on the other end.
\end{proposition}

\begin{proof}
Use the notation of Section~\ref{reflection} and take cones
with the CW topology. Coning each component of $Y$ separately
gives the $H$-space
\[
 Z_0=N\cup_Y\coprod_{w\in\calV}CX_w
     =U\cup_{\partial U}\coprod_{w\in\calV}CX_w .
\]
The inclusions $CM_w\subset CX_w$ induce a homotopy
equivalence $\Sigma\to Z_0$ of underlying spaces. Indeed,
each inclusion is a cofibration between contractible CW
complexes, so admits a strong deformation retraction fixing
$M_w$. These retractions glue to the identity on $U$.
Every map of a sphere into $\Sigma$ has image in a finite
subcomplex, hence in the Davis complex of a finite full
subgraph. The latter is contractible. Thus $\Sigma$ and
$Z_0$ are contractible by Whitehead's theorem.

The projection $EH\times_H Z_0\to BH$ has contractible
fibre. The first union defining $Z_0$ is a homotopy pushout
after applying $EH\times_H-$, since the gluings are along
subcomplexes. The terms for $N$ and $Y$ project by homotopy
equivalences to $Q_H$ and $\coprod_{[w]}V_w$, respectively,
by freeness. The term for the cones is
$\coprod_{[w]}EH\times_{H_w}CX_w$, which retracts to
$\coprod_{[w]}EH/H_w$ by contraction to the cone points.
On $EH\times_{H_w}X_w$ this retraction induces the projection
to $EH/H_w$. Under the equivalence with $V_w$ it classifies
$X_w\to V_w$. This identifies the homotopy pushout and its
maps to $BH$ as asserted.
\end{proof}

In particular, for any left $\Z H$-module $A$ we have a
Mayer--Vietoris sequence with the indicated local coefficients
\[
\begin{aligned}
 \cdots\longrightarrow H^i(H;A)&\longrightarrow
 H^i(Q_H;A)\oplus\bigoplus_{[w]}H^i(H_w;A)\\
 &\longrightarrow\bigoplus_{[w]}H^i(V_w;A)
 \longrightarrow H^{i+1}(H;A)\longrightarrow\cdots .
\end{aligned}
\]
The middle arrow is the difference of the two pullbacks.
For $H=J=J_p$ denote the cylinder by $Y_0$ and the sixteen
pairs $(V_w,H_w)$ by $(V_i,G_i)$. In particular
$H^*(Y_0;A)\cong H^*(J;A)$ as rings for any commutative
coefficient ring $A$ with trivial action.

To make the multiplication explicit, take singular cochains
with the Alexander--Whitney product. Put $V'=\coprod_i V_i$,
$B'=\coprod_i BG_i$ and denote the pullbacks to $V'$ by
$a_0:C^*(Q)\to C^*(V')$ and $b_0:C^*(B')\to C^*(V')$.
A cochain model for the ring of Proposition~\ref{ringmodel}
is
\[
 \mathcal D^n=C^n(Q)\oplus C^n(B')\oplus C^{n-1}(V').
\]
For $v=(x,y,z)$ of degree $n$ and $v'=(x',y',z')$ put
\[
\begin{aligned}
 dv&=(dx,dy,a_0x-b_0y-dz),\\
 vv'&=(x\smile x',y\smile y',
          z\smile a_0x'+(-1)^n b_0y\smile z').
\end{aligned}
\]
To verify this description orient the cylinder from $B'$
to $Q$. Send a cochain $w$ to its two end restrictions
and its evaluation $Kw$ on the standard prism of each
simplex of $V'$. The prism boundary formula gives
$dK+Kd=a_0\operatorname{res}_Q-b_0\operatorname{res}_{B'}$.
In the prism over $[v_0,\ldots,v_s]$ the simplex with
repeated vertex $v_j$ is
$[v_0^0,\ldots,v_j^0,v_j^1,\ldots,v_s^1]$ with sign $(-1)^j$.
Splitting its vertices at position $n$ in the cup product,
the terms with $j<n$ give the first summand of the third
coordinate and those with $j\ge n$ give the second.
This proves multiplicativity. Relative to the two ends,
the prism map induces the suspension isomorphism, since
collapsing the ends gives the reduced suspension of $V'$
with a disjoint basepoint added before suspension.
The exact sequences relative to the ends now give a
quasi-isomorphism $C^*(Y_0)\to\mathcal D^*$.

\begin{theorem}\label{discriminant}
The form $B_J$ is nondegenerate. Its Smith invariants are
$r-16$ copies of $1$, ten copies of $|c|/d$ and six copies
of $|c|$, where $r=\rank H^2(J;\Z)$. In particular
\[
 \coker B_J^\sharp\cong
   \big(\Z/(|c|/d)\Z\big)^{10}\oplus
   \big(\Z/|c|\Z\big)^6,\qquad
 |\det B_J|=\frac{|c|^{16}}{d^{10}} .
\]
\end{theorem}

\subsection{The chambers of the quotient}
Write $[4]=\{1,2,3,4\}$ and identify a color vector with
its support $T\subseteq[4]$. In the colored triangulation of
$P=\partial V$, the mirror of a vertex is its closed dual
block. In a simplex containing the vertex it consists of
the points at which the barycentric coordinate of that vertex
is maximal. Let $P^I$ be the union of the mirrors of colors
in $I$, with $P^\varnothing=\varnothing$.

The manifold $Q$ is obtained from sixteen copies $V_T$ of $V$
by identifying corresponding points of $V_T$ and
$V_{T\mathbin{\triangle}\{i\}}$ on each mirror of color $i$.
Indeed, absorb the radial collars of Section~\ref{reflection}
into the fillings. A ray from a corner meets the midplane of
a coordinate precisely when that coordinate is maximal at
the first exit from the corner cube. Thus the mirrors upstairs
are the lifts of the dual blocks in $P$. The copy of $X$ at
$w$ maps to $V_T$ by the covering projection, with $T$ the
color vector of $w$. Changing corners across a mirror amounts
to multiplying $w$ on the right by the corresponding generator.
This changes just the indicated bit.

Conversely, if two points have the same image under these
identifications, use $G$ to make their coordinates in $X$
equal. The generators for the mirrors through that point
commute, since their vertices belong to a common simplex.
Changing corners across the required mirrors makes the two
color vectors equal. The remaining change of label is left
multiplication by an element of $W^+$. This proves the
description of $Q$.

We continue to use integral coefficients. In $A=H_2(Q)$ let $a_T$ be the image of $a$
under the parametrization of $V_T$. Choose the orientation of
$Q$ to agree with that of $V_\varnothing$. Since the cycles
can be supported in the interiors of the chambers, we have
\begin{equation}\label{chamberform}
                  a_T\cdot a_U=(-1)^{|T|}c\,\delta_{TU}.
\end{equation}
Let $L_0=\sum_T\Z a_T$ and let $E=A\cap(L_0\otimes_\Z\Q)$
be its saturation.

\begin{lemma}\label{chambersaturation}
Put
\[
 z_I=\sum_{T\subseteq I}(-1)^{|I|-|T|}a_T,\qquad
 d_I=\begin{cases}1& |I|\le2,\\ d& |I|\ge3.\end{cases}
\]
The elements $z_I/d_I$ form a basis of $E$. In particular
$[E:L_0]=d^5$ and $\rank A\ge16(f_2+1)$.
\end{lemma}

\begin{proof}
Choose a cellular subdivision of $V$ in which all mirrors are
subcomplexes. There is an integral chain isomorphism
\begin{equation}\label{chamberchains}
              C_*(Q)\cong\bigoplus_{I\subseteq[4]} C_*(V,P^I).
\end{equation}
To see this, orient each copy of a cell by its parametrization
in $V$. For each of the four bits use the basis
$e_0,\delta=e_1-e_0$ of the free abelian group on its two
labels. For a cell in a mirror of color $i$ the two values
of bit $i$ are identified. This kills precisely the basis
tensors containing $\delta$ in position $i$. On passage
to a face there may be further such identifications. Hence
the tensors with $\delta$ in exactly the positions of $I$
give the relative chains of $(V,P^I)$, with the usual boundary.

Expanding $e_1=e_0+\delta$ shows that the map from the
chamber $V_T$ to the summand indexed by $I$ is the relative
chain projection if $I\subseteq T$ and zero otherwise.
By inclusion and exclusion, $z_I$ has only one component,
the image of $a$ in $H_2(V,P^I)$. Also
$a_T=\sum_{I\subseteq T}z_I$, so the $z_I$ form a basis of $L_0$.

For $1\le |I|\le2$, the space $P^I$ retracts by deformation
onto the full subcomplex on colors in $I$. In each simplex
set the coordinates outside $I$ equal to zero and normalize
the remaining coordinates to have sum one. The straight
line homotopy stays in $P^I$, since a maximal coordinate
of color in $I$ remains maximal throughout. The subcomplex
has dimension at most one. Hence $H_2(V)\to H_2(V,P^I)$
is injective with free abelian cokernel, the latter being a
subgroup of $H_1(P^I)$. Thus $z_I$ is primitive. This also
holds for $I=\varnothing$.

If $|I|=3$, the complement of $P^I$ in $P$ consists of
the open dual three-cells of the omitted color. Indeed all
proper faces of these blocks belong to other colors. Thus
$H_j(P,P^I)=0$ for $j=1,2$. By the exact sequence of the
triple, $H_2(V,P^I)\to H_2(V,P)$ is an isomorphism.
For $|I|=4$ it is the identity. Under the identification
\[
 H_2(V,P)\cong H^2(V)\cong\Hom_\Z(H_2(V),\Z)
\]
given by duality and freeness of $H_1(V)$, the image of
$a$ is $x\mapsto a\cdot x$. Its divisibility is exactly $d$.

Taking homology in \eqref{chamberchains} now gives the
asserted basis. Five subsets have size at least three, giving
the stated index. Each of the sixteen summands in degree
two has rank at least $\rank H_2(V)=f_2+1$, as required.
\end{proof}

\subsection{The orthogonal complement}
For a free abelian group $D$ write $D^*=\Hom_\Z(D,\Z)$.

\begin{lemma}\label{cuplattice}
The map $\alpha\mapsto[Q]\frown\kappa^*\alpha$ identifies
$(H^2(J;\Z),B_J)$ isometrically with $E^\perp$ in the
unimodular lattice $A$.
\end{lemma}

\begin{proof}
The first homology groups of $Q$ and $J$ are free abelian.
Thus $\kappa^*$ in degree two is restriction of integral
functionals along $\kappa_*:A\to H_2(J)$. By \eqref{adjoin}
and $\Hom_\Z(S,\Z)=0$, a functional on $A$ extends if and
only if it vanishes on all $a_T$, and the extension is unique.
This condition is equivalent to vanishing on $E$. Under
duality on $Q$ the resulting subgroup of $A^*$ corresponds
to $E^\perp$. Naturality of cup product gives
\[
 \langle\alpha\smile\beta,u\rangle
    =\langle\kappa^*\alpha\smile\kappa^*\beta,[Q]\rangle,
\]
which proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{discriminant}]
By \eqref{chamberform}, $E$ is nondegenerate, and so is
$E^\perp$. Both are primitive in $A$. Since $A$ is unimodular,
restriction $A\to E^*$ is surjective with kernel $E^\perp$.
The same argument applies to $E^\perp$, whose orthogonal
complement is $E$ by saturation. Hence both discriminant
groups are isomorphic to $A/(E+E^\perp)$.

It remains to compute the Smith invariants of $E$. Expanding
the two alternating sums in \eqref{chamberform} gives
\[
 z_I\cdot z_K=(-1)^{|I|+|K|}c
                    \sum_{T\subseteq I\cap K}(-1)^{|T|}.
\]
In the Gram matrix of $E$ index rows by $I$ and permute the
columns so that column $K$ corresponds to $K^c=[4]\setminus K$.
Order both index sets by increasing cardinality. The entry
in position $(I,K)$ is zero unless $I\subseteq K$, in which
case it equals
\[
   (-1)^{|I|+|K|}\frac{c}{d_I d_{K^c}}
    =(-1)^{|I|+|K|}\frac{d_K}{d_I}\,
                     \frac{c}{d_Kd_{K^c}} .
\]
Here $d_I$ divides $d_K$. Factoring $c/(d_Kd_{K^c})$ out
of each column leaves an integral upper triangular matrix
with diagonal entries one. Thus the Gram matrix is integrally
equivalent to a diagonal matrix with ten entries $c/d$ and
six entries $c$. The conclusion follows from
Lemma~\ref{cuplattice}, since
$r=\rank A-16\ge16f_2\ge16$ by Lemma~\ref{chambersaturation}.
\end{proof}

\begin{corollary}\label{radical}
Let $q\ne p$ be a prime. The image of
$H^2(J;\Z)/qH^2(J;\Z)$ in $H^2(J;\mathbb F_q)$ has
codimension sixteen. The radical of the cup product
restricted to this image has dimension
\[
             6\,\mathbf 1_{q\mid c}+10\,\mathbf 1_{q\mid c/d}.
\]
\end{corollary}

\begin{proof}
The coefficient sequence gives injectivity. Since $H_1(J;\Z)$
is free and $S/qS\cong\mathbb F_q$, universal coefficients
give $\dim_{\mathbb F_q}H^2(J;\mathbb F_q)=r+16$.
Evaluation on the reduction of $u$ gives the reduction of
$B_J$ on the indicated image. Its nullity is the number of
Smith invariants divisible by $q$.
\end{proof}

\subsection{Groups with the same integral homology}
\begin{theorem}\label{families}
For each prime $p$ and each integer $m\ge1$ there are
$m$ pairwise nonisomorphic groups satisfying
Theorem~\ref{main} with isomorphic integral homology groups
in every degree and identical Euler characteristics over
each field. They can be distinguished by the discriminants
of their integral cup products in degree two.
\end{theorem}

\begin{proof}
Fix the complex of Section~\ref{chainsection} and a prime
$q\ne p$. Use Proposition~\ref{realize} with
$(c,d)=(q^i,1)$ for $0\le i<m$. Theorem~\ref{discriminant}
gives absolute discriminants $q^{16i}$ independently
of the triangulations of the boundaries. A group isomorphism
preserves the cup product and takes a generator of fourth
homology to a generator, so it preserves the absolute
discriminant.

It remains to arrange equal ranks. Before barycentric
subdivision let $v_i,t_i$ count vertices and tetrahedra
in a triangulation of the $i$-th boundary. A stellar
subdivision of a tetrahedron adds one vertex and three
tetrahedra. One can instead follow it by a $2$--$3$ move
across one of the original faces. The new vertex and the
opposite vertex on the other side of that face are not yet
joined by an edge. Thus the two tetrahedra sharing the face
can be replaced by the three about this new edge, adding
one further tetrahedron. Both choices can be repeated.
For each $v\ge v_i$ one can consequently obtain every
integer number of tetrahedra in
\[
          [t_i+3(v-v_i),\,t_i+4(v-v_i)] .
\]
These finitely many intervals have a common integer for
all sufficiently large $v$. The remaining face numbers
are then equal as well, by the Euler relation and counting
triangle incidences in a closed three-manifold.
Lemma~\ref{Hone}, \eqref{rankformula} and
Proposition~\ref{integral} give identical integral homology.
Universal coefficients now give equality of the Euler
characteristics over each field.
\end{proof}

For example, the three choices $(1,1),(q,q),(q,1)$
can also be made with identical homology. Their restricted
pairings in Corollary~\ref{radical} have radicals of
dimensions $0,6,16$, respectively.

\subsection{A fixed absolute discriminant}
Let $\tau$ denote the divisor function.

\begin{corollary}\label{sameabs}
Let $N\ge1$ be an integer prime to $p$. There are
$\tau(N)$ pairwise nonisomorphic groups as in
Theorem~\ref{main} with the same integral homology in all
degrees, the same Euler characteristic over each field
and the same absolute discriminant $N^{48}$ in degree two.
Their Smith invariants are pairwise distinct.
\end{corollary}

\begin{proof}
Fix the complex of Section~\ref{chainsection}. For each
positive divisor $t$ of $N$ use Proposition~\ref{realize}
with
\[
         d_t=(N/t)^8,\qquad c_t=N^8/t^5,\qquad c_t/d_t=t^3 .
\]
Since $t\mid N$ and $p\nmid N$, we have $d_t\mid c_t$
and $p\nmid c_t$. Choosing the boundary triangulations as
in Theorem~\ref{families} gives the same integral homology
and hence the same Euler characteristics over each field. Apart from the
$r-16$ initial units, Theorem~\ref{discriminant} gives
ten entries $t^3$ and six entries $N^8/t^5$. Their
product is $N^{48}$ and their largest entry determines $t$.
An isomorphism would preserve the Smith invariants even
if it reversed the generator of fourth homology.
\end{proof}

At this common rank we have exhausted the lists of Smith
invariants allowed by Theorem~\ref{discriminant} for
absolute discriminant $N^{48}$.
Indeed, put $x=|c|/d$. For a prime $q$ write $a=v_q(N)$,
$u=v_q(x)$ and $v=v_q(d)$. The equation
$x^{16}d^6=N^{48}$ gives
\[
          16u+6v=48a,\qquad (u,v)=(3j_q,8(a-j_q)),\quad
                            0\le j_q\le a .
\]
Thus the possible lists correspond to the divisors
$t=\prod_{q\mid N}q^{j_q}$.
Smith equivalence allows independent changes of basis in
the source and target. The additional invariant needed for
integral isometry here is parity.

For a prime $N=q\ne p$ the choices $(c,d)=(q^3,1)$ and
$(q^8,q^8)$ have absolute discriminant $q^{48}$.
The restricted pairings of Corollary~\ref{radical} have
nullities $16$ and $6$. Taking $N=q^{m-1}$ gives a family
of size $m$ with fixed absolute discriminant within the
family. The common homology may depend on $m$.

\subsection{The integral isometry class}
For $m>0$ denote by $H(m)$ and $O(m)$ the lattices with matrices
\[
             \begin{pmatrix}0&m\\m&0\end{pmatrix},
       \qquad\begin{pmatrix}m&0\\0&-m\end{pmatrix},
\]
respectively. Powers denote orthogonal sums. A lattice is even
if every vector has even square.

\begin{proposition}\label{cupisometry}
Put $x=|c|/d$ and $y=|c|$. The rank $r$ is even and
\[
 B_J\cong H(y)^3\perp H(x)^4\perp P_x\perp U,
 \qquad
 P_x=\begin{cases}
  O(x)& x\text{ even and }d\text{ odd},\\
  H(x)&\text{otherwise}.
 \end{cases}
\]
Here $U$ is a sum of $r/2-8$ copies of $H(1)$, with one
copy replaced by $O(1)$ if $B_J$ is odd. Thus in this
construction the Smith invariants and parity determine the
integral isometry class.
\end{proposition}

\begin{proof}
Write $A_I=H_2(V,P^I)$ and let $q_{IK}:A_I\to A_K$ be
the natural map for $I\subseteq K$. We use the decomposition
$A=\bigoplus_I A_I$ of \eqref{chamberchains}. The involution
$s_i$ changing bit $i$ reverses orientation. Since it exchanges
$e_0$ and $e_1$, for $v\in A_K$ we have
\[
 s_iv=\begin{cases}
        -v&i\in K,\\
        v+q_{K,K\cup\{i\}}v&i\notin K.
       \end{cases}
\]
Thus $u\cdot v=0$ for $u\in A_I$, $v\in A_K$ if
$I\cap K\ne\varnothing$. We claim also that
\begin{equation}\label{mirrorpair}
 u\cdot v=-u\cdot q_{K,K\cup\{i\}}v
                    \qquad(i\notin I\cup K).
\end{equation}

Indeed $u$ is represented by the alternating sum of copies of
a relative cycle in the chambers $V_T$, $T\subseteq I$.
We may arrange that it misses all mirrors of colors outside $I$.
To see this, on each boundary simplex let $s$ be the sum of
the coordinates of colors in $I$. For $s>0$ move towards the
point obtained by normalizing these coordinates and discarding
the others, through the fraction $\min(1,4s)$ of the segment.
Fix points with $s=0$. This gives a continuous homotopy
preserving each mirror of a color in $I$, since a maximal
coordinate of such a color remains maximal. On $P^I$ we have
$s\ge1/4$, so the final image there misses every other color.
Extend the homotopy over a collar, also pushing the points of
$P\setminus P^I$ inwards by a small multiple of their distance
from $P^I$, tapering both motions to zero at the inner end.
For $I=\varnothing$ just push the whole boundary inwards.
The relative boundaries still cancel in pairs along each
selected mirror, as do their homotopy traces. Choose the representative for
$v$ in the same way, using $K$ in place of $I$. Now $u$ and
$s_iv$ have disjoint representatives on opposite sides of
the mirrors of color $i$. This proves \eqref{mirrorpair}.

Represent the $a_T$ in chamber interiors. By the chamber
supports and the involutions,
$u\cdot a_T=u\cdot a_\varnothing$ for $T\subseteq I$ and
is zero otherwise. Inverting these subset sums gives
\[
 E^\perp=\bigoplus_I B_I,\qquad
 B_I=\{u\in A_I:u\cdot a_\varnothing=0\}.
\]
By \eqref{mirrorpair} with one argument $a_\varnothing$,
$q_{IK}(B_I)\subseteq B_K$. Put $e_I=z_I/d_I$ as in
Lemma~\ref{chambersaturation}. For $u\in A_I$ we have
$u\cdot e_{I^c}=(-1)^{|I^c|}(u\cdot a_\varnothing)/d_{I^c}$.
Thus $B_I$ is the annihilator of $e_{I^c}$ in $A_I$.

We split off complementary pairs $(I,I^c)$ in order of
increasing $|I|$, taking each pair once with $|I|\le2$.
The summand $A_{I^c}$ is totally isotropic and orthogonal
to all remaining summands except $A_I$, since all proper
subsets of $I$ have been removed. For $K$ outside this pair
we need only consider $K\subsetneq I^c$. Adding one color at
a time from $K$ to $I^c$ in \eqref{mirrorpair} gives
\[
 u\cdot v=(-1)^{|I^c|-|K|}u\cdot q_{K,I^c}v
                  \qquad(u\in A_I,\ v\in A_K),
\]
since the relative maps compose. Replace $v$ by
$v-(-1)^{|I^c|-|K|}q_{K,I^c}v$. This kills the pairing with
$A_I$ and leaves all pairings among the other summands
unchanged. As $q_{K,I^c}B_K\subseteq B_{I^c}$, the shear and its
inverse preserve $\bigoplus_K B_K$. The same calculation now
applies in the original coordinates on the remaining summands.

Each resulting block of $A$ is unimodular. Its cross pairing
is perfect, since both sides are totally isotropic for
$I\ne\varnothing$. For $I=\varnothing$ the second side is
totally isotropic and the ranks agree by relative duality,
so the same conclusion follows by taking determinants.
Now $A_I\to B_{I^c}^*$ is onto with kernel $\Z e_I$,
by primitivity. Pairing with $e_{I^c}$ identifies
$A_I/B_I$ with $\Z$. Hence the restricted cross pairing has
cokernel
\[
 A_I/(B_I+\Z e_I)\cong
 \Z/\big(y/(d_Id_{I^c})\big)\Z ,
\]
since $e_I\cdot e_{I^c}=c/(d_Id_{I^c})$ by \eqref{chamberform}.
Smith bases for the seven pairs with both sides nonempty
give three $H(y)$, four $H(x)$ and copies of $H(1)$.

For the remaining pair take bases $u_i,b_i$ of the two
restricted sides with Gram matrix
\[
 \begin{pmatrix}F&D\\ D&0\end{pmatrix},
 \qquad D=\operatorname{diag}(1,\ldots,1,x).
\]
Here $F$ is the form on $a^\perp$ in $H_2(V)$, since the
empty summand lies in the reference chamber. The perfect cross
pairing identifies the opposite summand with $H_2(V)^*$ and
its restricted side with the functionals vanishing on $a$.
There is a unit position before the last. Indeed the first
side has rank $f_2\ge2$, since each orbit of triangles of
$L_0$ gives six orbits after barycentric subdivision.
As $a^\perp$ is the kernel of an integral functional,
its last basis vector $v$ is primitive in $H_2(V)$.
Every functional vanishing on $a$ takes $v$
into $x\Z$. Extending $a$ to a basis therefore gives
$v=ka+xw$ with $(k,x)=1$. Since $v\cdot a=0$,
\[
                       v^2=x^2w^2-k^2c .
\]
In particular $x\mid v^2$, and if $x$ is even then
$v^2/x\equiv d\pmod2$.

Write $D_i=D_{ii}$. For $i\ne j$ the changes
$u_i\mapsto u_i+t u_j$, $b_j\mapsto b_j-t(D_j/D_i)b_i$
preserve $D$ whenever the coefficients are integral.
If $F$ is odd, arrange that one unit position has odd square,
adding $v$ there if necessary. Use that odd vector to make
the other unit positions even. If $x$ is odd and the last
square is odd, add $x$ times the chosen odd vector to $v$.
Its square remains divisible by $x$ and is now even.
Adding combinations of the $b_j$ to the $u_i$ changes $F$
by $DS+S^{\mathsf t}D$ for an arbitrary integral matrix $S$.
This kills all off-diagonal entries, since at most one $D_i$
is nonunit, and reduces each diagonal entry modulo $2D_i$
to $0$ or $D_i$. These give $H(D_i)$ or $O(D_i)$, respectively,
using $u_i,b_i-u_i$ in the latter case. This proves the
formula by Lemma~\ref{cuplattice}. In the Smith list the
entries in positions $r$ and $r-6$ recover $y$ and $x$.
\end{proof}

\begin{corollary}\label{twoparities}
For every $N\ge1$ prime to $p$, at a suitable common rank
there are exactly $2\tau(N)$ integral isometry classes in
this construction with absolute discriminant $N^{48}$.
They can be realized by pairwise nonisomorphic groups with
the same integral homology and the same Euler characteristic
over each field.
\end{corollary}

\begin{proof}
Use both parities for each choice of $c,d$ in
Corollary~\ref{sameabs}. In a basis starting with $a$ prescribe
the first row $(c,d,0,\ldots,0)$. Choose each diagonal entry
congruent modulo two to the corresponding entry of the
first row. Then $w^2\equiv a\cdot w\pmod2$ for every $w$,
so the restriction to $a^\perp$ is even. Instead giving the
third basis vector square one makes this restriction odd.
Lemma~\ref{adjust} realizes both forms, and the argument of
Theorem~\ref{families} makes all the homology groups agree.
Proposition~\ref{cupisometry} gives exactly two possibilities
for each of the $\tau(N)$ lists. Every plane in its formula
is isometric to its negative, so reversing the generator
of fourth homology does not identify distinct classes.
\end{proof}

For $N=1$ the two forms are unimodular. One is a sum of
hyperbolic planes and the other represents $1$. The count
above concerns the pairings, with no upper bound asserted
for the number of groups realizing a given pairing.

\section{Prescribing torsion in subgroups of index two}\label{double}

The torsion term in Theorem~\ref{finiteJ} cannot be determined
from the index. In fact one can prescribe it in several double
covers at once, independently of the jumps.

\begin{theorem}\label{torsionlist}
Fix $\mathcal P$ and the positive integers $d_p$ of
Theorem~\ref{jumps}. Given a finite list $T_1,\ldots,T_m$
of finite abelian groups, one can choose a single group $J$
in that theorem with distinct subgroups $H_1,\ldots,H_m$ of
index two such that, for some integers $a,b$ independent of $i$,
\[
\begin{aligned}
 H_1(H_i;\Z)&\cong\Z^a\oplus T_i,\\
 H_2(H_i;\Z)&\cong\Z^b\oplus T_i\oplus
                 \bigoplus_{p\in\mathcal P}\Z[1/p]^{32d_p}.
\end{aligned}
\]
The remaining integral homology groups are independent of $i$.
For $\mathcal P=\{p\}$ and $d_p=1$ the group $J$ is a group
of Theorem~\ref{main}.
\end{theorem}

\begin{proof}
We use integral coefficients. Write
$T_i=\bigoplus_{j=1}^s\Z/n_{ij}\Z$, using factors of order
one to take the same $s\ge1$ throughout. In the construction
of Theorem~\ref{jumps}, $H_1(V)$ is free abelian and can
be made of rank at least $s$ by further subdividing the
initial telescope in one block. This follows from
Corollary~\ref{nonfp} and Lemma~\ref{localclass}. Choose
members $x_1,\ldots,x_s$ of a basis. Since
$\pi_1(P)\to\pi_1(V)$ is onto for $P=\partial V$, there
are oriented loops in $P$ representing $n_{ij}x_j$ in $V$.
By general position in the three-manifold $P$ take all
these loops to be disjoint embedded PL circles. Denote the
union for a fixed $i$ by $C_i$.

Since $P$ is oriented, the circles have disjoint solid torus
neighborhoods. Give the solid tori identical triangulations
with their cores as subcomplexes. Extend the boundary
triangulations over the complement using collars, and take
a barycentric subdivision. Call the
resulting triangulation $K$. In $K$ each $C_i$ is a full
subcomplex, since its simplices correspond to chains of
faces in the original subcomplex. Thus each tetrahedron
contains at most one edge of $C_i$. The numbers of such
edges and their incidences with triangles and tetrahedra
are independent of $i$, since their stars lie in the
chosen solid tori.

Use $\operatorname{sd}K$ for the mirrors of $J$. Fix $i$ and
call the edges of $C_i$ selected. Split color $2$ into
$2_s,2_u$ according as the edge of $K$ is selected or
unselected. Both occur. This gives a coloring homomorphism
\[
             W_M\rtimes G\longrightarrow(C_2)^5
\]
trivial on $G$, since the coloring is lifted from $P$.
It is onto, and identifying the two new basis vectors
recovers the original coloring. Its kernel $H_i$ therefore
has index two in $J$. These kernels are distinct. Indeed,
the product of the reflections for a lift of a selected
edge and a lift of an edge outside all the circles belongs
to $J$ and lies in all the other kernels but not in $H_i$.
Such an outside edge exists, for instance in the complement
of the solid tori.

The chamber description of Section~\ref{cup} now gives
$Q_i=N/H_i$ with thirty-two copies of $V$. Put
$\mathcal C=\{1,2_s,2_u,3,4\}$. As in
\eqref{chamberchains}, the basis $e_0,e_1-e_0$ in each
coordinate gives
\[
             H_1(Q_i)\cong
                \bigoplus_{I\subseteq\mathcal C} H_1(V,P^I),
\]
where $P^I$ is the union of the mirrors of colors in $I$.
For nonempty $I$, it retracts by deformation onto the full
subcomplex $K_I$ of $\operatorname{sd}K$ on these colors by
the same normalization of barycentric coordinates. Thus
\begin{equation}\label{relativefirst}
 H_1(V,P^I)\cong
 \big(H_1(V)/\im(H_1(K_I)\to H_1(V))\big)
                       \oplus\widetilde H_0(K_I).
\end{equation}
Indeed the last term is free abelian. We compute this
expression for all choices of $I$.

For $I=\{1,2_s\}$ we have the subdivision of $C_i$ together
with the remaining vertices of $K$ as isolated points. Its
image in $H_1(V)$ is generated by the $n_{ij}x_j$. Thus
\eqref{relativefirst} has torsion $T_i$ and free rank
independent of $i$. For $\{3,2_s\}$ and $\{4,2_s\}$ the
graph is a disjoint union of stars and isolated vertices,
since no triangle or tetrahedron contains two selected
edges. Its number of components is independent of $i$ by
the choice of the solid tori. Single colors and the pair
$\{2_s,2_u\}$ give discrete sets of fixed size.

Any two full original colors give a connected graph
surjecting on $H_1(P)$. Indeed paths and loops in $P$ can
avoid the complementary two-color graph by general position.
The complement retracts onto the given graph by normalizing
the two retained coordinates. Thus if $I$ contains two
full original colors, $K_I$ is connected and maps onto
$H_1(V)$ in degree one, since each additional vertex belongs
to a tetrahedron with all four original colors. This covers
in particular all $I$ with $|I|\ge3$.

It remains to pair $2_u$ with one of $1,3,4$. In the graph
for the two full original colors, paths with endpoints
retained and loops can be moved off the barycenters of the
selected edges. Write $ab$ for such an edge, denoting
simplices also by their barycenters. Delete backtracks. For color $1$ replace
$a,ab,b$ by $a,av,v,bv,b$ in a triangle $abv$. For color
$3$, the triangles through $ab$ are cyclically ordered by
its link. For consecutive triangles $abv,abw$, use the path
\[
                    abv,\ av,\ avw,\ aw,\ abw
\]
in the tetrahedron $abvw$. For color $4$, consecutive
tetrahedra about $ab$ share a face $abv$ and can be joined
through $av$. All replacement edges of $K$ are unselected.
Concatenating consecutive detours works for any two incident
triangles or tetrahedra, since the closed star of $ab$ is
contractible. The remaining graph is therefore connected
and still surjects on $H_1(P)$. This completes the calculation,
as $I=\varnothing$ contributes just $H_1(V)$.

Thus $H_1(Q_i)\cong\Z^a\oplus T_i$. More explicitly, put
$\beta=\rank H_1(V)$ and let $m_0$ be the number of vertices
of $\operatorname{sd}K$. Let $e_s$ count selected edges
of $K$ and let $\eta_3,\eta_4$ count their incidences with
triangles and tetrahedra, respectively. Write $v,e,f,t$
for the face numbers of $K$, so $m_0=v+e+f+t$.
The only contributions to $a$ come from the following
sets. For $\{1,2_s\}$ the $s$ circles and $v-e_s$
isolated vertices give $s+v-e_s$ components, and the
image in $H_1(V)$ has rank $s$.
\[
\begin{array}{lc}
\hline
 I & \text{contribution to }a\\
\hline
 \varnothing & \beta\\
 \text{all five singletons together} & 5\beta+m_0-5\\
 \{2_s,2_u\} & \beta+e-1\\
 \{1,2_s\} & \beta+v-e_s-1\\
 \{3,2_s\} & \beta+f+e_s-\eta_3-1\\
 \{4,2_s\} & \beta+t+e_s-\eta_4-1\\
\hline
\end{array}
\]
For the last two rows we used that a forest has one
more vertex than edge per component. Summing gives
\[
               a=10\beta+2m_0-9+e_s-\eta_3-\eta_4 .
\]
By manifold duality and $\chi(Q_i)=2\chi(Q)$,
\[
        H_2(Q_i)\cong\Z^{2\chi(Q)-2+2a}\oplus T_i .
\]
Each vertex stabilizer $wGw^{-1}$ lies in $H_i$ because
the refined coloring is trivial on $G$. Thus the fillings
in $Q_i$ are still copies of $V$. By \eqref{multih1} and the edge calculation of
Theorem~\ref{jumps}, $Q_i\to BH_i$ induces isomorphisms
outside degree two and an exact sequence
\[
 0\longrightarrow H_2(Q_i)\longrightarrow H_2(H_i)
    \longrightarrow\bigoplus_p D_p^{32d_p}\longrightarrow0 .
\]
The block classes $a_l$ in these thirty-two chambers have
diagonal intersection matrix with entries $\epsilon_l=\pm1$.
Thus $x\mapsto\sum_l\epsilon_l(x\cdot a_l)a_l$ splits off
their free span even in the presence of torsion. As in
Theorem~\ref{jumps}, each local map from $\Z[1/p]$ sends
$1$ to the corresponding block class and induces an
isomorphism modulo $\Z$ onto its own copy of $D_p$.
Projecting a relation to the displayed quotient therefore
leaves only these identifications. It follows that the
complement of the span of the $a_l$ is unchanged and each
$\Z a_l$ is replaced by $\Z[1/p]$ for its prime $p$.
This gives $b=2\chi(Q)-2+2a-32\sum_p d_p$.
Finally $H_3(Q_i)\cong\Z^a$ and $H_4(Q_i)\cong\Z$ by
duality, proving the remaining assertion.
\end{proof}

The group $J$ depends on the list. Indeed a fixed finitely
generated group has only finitely many maps to $C_2$, hence
only finitely many index-two subgroups.

For example, take $T_i=\Z/2^i\Z$ for $1\le i\le m$.
The resulting subgroups are pairwise nonisomorphic even
though their Betti numbers agree in every degree over
every field. Indeed, for each $i$ the tensor and first
$\Tor$ terms of $T_i$ over a field both have dimension one
in characteristic two and zero otherwise. Their Euler
characteristic jumps are $32d_p$ at the prescribed primes
by restriction of the free resolutions.

\section{Integral duality and finiteness in half the dimension}\label{descent}

Fisher, Italiano and Kielak \cite[Theorem~5.6]{FIK} prove that
for the kernel of an epimorphism from an orientable
$\PD_{n+1}(\Z)$-group onto $\Z$, type
$\FP_{\lfloor(n+1)/2\rfloor}(\Z)$ suffices for integral duality
in dimension $n$. Here we assume no ambient group. We allow
the dimensions and orientation characters over the finite prime
fields to vary. By a $\PD_m(k)$-group over a field $k$ we mean
a group of type $\FP(k)$ whose group-ring cohomology is
one-dimensional over $k$ in degree $m$ and zero otherwise.

\begin{theorem}\label{threshold}
Let $n\ge2$ and let $H$ be an orientable $\PD_n(\Q)$-group.
Suppose that for every prime $p$ the group $H$ is a
$\PD_{n_p}(\F)$-group with $n_p\ge\lfloor n/2\rfloor$.
Then $H$ is an orientable $\PD_n(\Z)$-group if and only if
it is of type $\FP_{\lceil n/2\rceil}(\Z)$. In this case
$n_p=n$ and the orientation character over $\F$ is trivial
for every $p$.
\end{theorem}

When $n_p=n$ and all the characters are trivial, the
equivalence is \cite[Theorem~D\textup{(i)}--\textup{(ii)}]{LW}.
Indeed extension of scalars to a larger field commutes with
dualizing a finite resolution by finitely generated projectives.
We adapt the syzygy argument of \cite[\S3]{LW} and then show
that a shortest integral resolution forces the dimensions to agree.

\begin{proof}
Necessity follows from the definition. Assume
$\FP_{\lceil n/2\rceil}(\Z)$ and put $R=\Z H$, $S=\Q H$
and $T=S/R$. Over each prime field we may take a finite
projective resolution with finitely generated terms of length
equal to the duality dimension. Indeed, above that dimension
the last dual differential is onto, hence split onto. Dualizing
the splitting and using reflexivity shortens the resolution.
Every augmented projective $R$-resolution of $\Z$ splits over
$\Z$, since its syzygies are free abelian. It therefore remains
a resolution modulo every prime. In particular,
\[
                H^i(H;R/pR)=0\qquad(i\ne n_p).
\]

\smallskip
\noindent\textit{Finite generation through degree $n$.}
Suppose $H$ is of type $\FP_r(\Z)$, where
$\lceil n/2\rceil\le r<n$. Take a projective resolution $P$
finite through degree $r$, put $K=\ker\partial_r$ and
$j=n-r-1$. We have
\[
             j<\lfloor n/2\rfloor\le n_p,\qquad j+1\le r .
\]
Filtering $R/dR$ by the prime factors of $d>0$ gives
$H^j(H;R/dR)=0$. Since $P_j$ is finitely generated, every
$T$-valued $j$-cocycle takes values in $d^{-1}R/R\cong R/dR$
for some $d$. Thus $H^j(H;T)=0$.

Extend the rationalization of $P$ through degree $r$ to a
resolution $C$ of length $n$ by finitely generated projective
$S$-modules. This follows by successive applications of
Schanuel's lemma, comparing with a finite rational resolution.
Put $C_i^\vee=\Hom_S(C_{n-i},S)$, with the left action given
by inversion and differential given by precomposition.
Rational duality makes $C^\vee$ a projective resolution of $\Q$.
Choose comparison maps $F:C\to C^\vee$ and $U:C^\vee\to C$
lifting the identity, and a homotopy
$1-UF=\partial h+h\partial$.

Write $P_i^*=\Hom_R(P_i,R)$ with the same left action.
Since $P_r$ and $P_{j+1}$ are finitely generated, there is
an integer $D>0$ with $DF_r(P_r)\subseteq P_{j+1}^*$.
For $z\in K$ take $y\in C_{r+1}$ with $\partial y=z$.
The $S$-valued $j$-cochain $w=DF_{r+1}(y)$ on $P$ satisfies
$\delta w=DF_r(z)$. Thus $w$ modulo $R$ is a cocycle.
By $H^j(H;T)=0$ we have $w=b+\delta a$, where $b\in P_j^*$
and $a$ lifts a $T$-valued primitive by projectivity of
$P_{j-1}$. For $j=0$ take $w=b$. Since
$\partial U_{r+1}\delta a=0$ when $j>0$, the homotopy gives
\[
               Dz=\partial U_{r+1}b+D\partial h_r(z).
\]
The two maps on the right, restricted to $P_j^*$ and $P_r$,
have finitely generated images in $\Q\otimes_\Z K$.
Clearing denominators on generators of their sum gives
a finitely generated submodule $L\subseteq K$ containing
$mK$ for some integer $m>0$.

For each prime $p$, Schanuel's lemma applied after reduction
shows that $K/pK$ is finitely generated over $\F H$.
Writing $m=p_1\cdots p_t$, $m_0=1$, $m_i=p_1\cdots p_i$,
we see that $m_{i-1}K/m_iK$ is a quotient of $K/p_iK$.
Thus $K/mK$ and $K/L$ are finitely generated. So is $K$,
which gives $\FP_{r+1}(\Z)$ and completes the induction.

\smallskip
\noindent\textit{A finite projective resolution.}
Let $M$ be the $n$th syzygy, the image of $\partial_n$
in a resolution finite through degree $n$. Take an exact
sequence $0\to B\to R^s\xrightarrow{q} M\to0$ with $s$ finite.
Since $\Q\otimes_\Z M$ is projective, clearing denominators
on generators of $M$ in a rational section gives an $R$-map
$v:M\to R^s$ with $qv=e\,1_M$ for some integer $e>0$.
Thus $M/pM$ is projective for $p\nmid e$, so $n_p\le n$
at all such primes. Put
\[
                    d=\max\big(\{n\}\cup\{n_p:p\mid e\}\big).
\]
We also have
\[
              eB\subseteq(e\,1_{R^s}-vq)(R^s)\subseteq B .
\]
The middle module is finitely generated, and so is each
$B/pB$ by Schanuel's lemma after reduction. The preceding
filtration argument gives finite generation of $B$.
Each later syzygy is again rationally projective. Repeating
this argument up to degree $d$ gives $\FP_d(\Z)$.

Now take $M$ to be the $d$th syzygy and choose $B,q,v,e$
anew as above. Every $M/pM$ is projective since $d\ge n_p$.
Reduction of a free resolution of $M$ and adjunction give
\[
 \Ext_R^1(M,B/pB)\cong\Ext_{\F H}^1(M/pM,B/pB)=0 .
\]
As $B$ is torsion-free, multiplication by every prime on
$\Ext_R^1(M,B)$ is onto. Multiplication by $e$ is also zero,
since $e\,1_M$ factors through $R^s$. Hence $q$ splits.
This proves that $M$ is projective.

\smallskip
\noindent\textit{The duality dimension.}
Let $\ell$ be the least length of a resolution of $\Z$ by
finitely generated projective $R$-modules. Then $\ell\ge n$
and $V=H^\ell(H;R)$ is a nonzero finitely generated right
$R$-module, by the shortening argument above. Dualizing this
resolution commutes with rationalization. If $\ell>n$, then
$V$ is torsion as an abelian group. A common multiple of the
orders of its $R$-generators kills $V$. For any prime $p$
dividing its exponent both $V[p]$ and $V/pV$ are nonzero,
since the $p$-primary part is nonzero of bounded exponent.
The coefficient sequence for multiplication by $p$ gives
\[
 H^{\ell-1}(H;R/pR)\twoheadrightarrow V[p],\qquad
 H^\ell(H;R/pR)\cong V/pV .
\]
This contradicts concentration in one degree. Hence $\ell=n$.

The image of $V$ in its rationalization $\Q$ is nonzero and
finitely generated over $\Z$, since the action is trivial.
It is therefore infinite cyclic. Thus $V/pV\ne0$ for every
$p$, forcing $n_p=n$. For $0\le i\le n$ multiplication by
each prime on $H^i(H;R)$ is now injective by the coefficient
sequence. Rational duality gives vanishing for $i<n$ and
identifies $V$ with its infinite cyclic image. The action
on $V$ and hence on each $V/pV$ is trivial.
\end{proof}

\begin{corollary}\label{lowdim}
In Theorem~\ref{threshold} the lower bound on $n_p$ is
automatic for $2\le n\le5$.
\end{corollary}

\begin{proof}
Rational duality implies that $H$ is infinite and of type
$\FP_1(\Q)$, hence finitely generated. For any field $k$
the module $k^H$ of all functions on $H$ is coinduced from
the trivial subgroup. Thus $H^1(H;k^H)=0$. The inclusion
$kH\subset k^H$ identifies $H^1(H;kH)$ with the functions
$f:H\to k$ for which $gf-f$ has finite support for each
$g\in H$, modulo constants and finitely supported functions.

On a left Cayley graph for a finite symmetric generating set,
$f$ changes value on only finitely many edges. Deleting them
leaves finitely many components on which $f$ is constant.
A nonzero class requires at least two infinite components.
The indicator of one such component
changes only across deleted edges and gives a nonzero class
in $H^1(H;\Q H)$, contradicting rational duality.
Thus $H^1(H;kH)=0$, and $H^0(H;kH)=0$ by infinitude.
Taking $k=\F$ gives $n_p\ge2\ge\lfloor n/2\rfloor$.
\end{proof}

In particular, a finitely presented orientable $\PD_4(\Q)$-group
with Poincar\'e duality in some dimension over each $\F$
is an orientable $\PD_4(\Z)$-group. Indeed a finite presentation
gives type $\FP_2(\Z)$ by the cellular chains of the universal
cover of the presentation complex.

\medskip
\noindent\textit{Acknowledgment.}
Written comments on version~2 contributed to the proofs of
Propositions~\ref{evensign}, \ref{localcap}, \ref{ringmodel}
and~\ref{cupisometry} and Theorem~\ref{threshold}.
Comments on version~3 supplied Corollary~\ref{lowdim} and its proof.

\medskip
\noindent\textit{Declaration on the use of AI.}
The authors used OpenAI Codex to help construct examples,
develop and check proofs, review the literature, and draft
and revise the manuscript. The authors take full responsibility
for the mathematical arguments, the references, and the final text.


\begin{thebibliography}{99}
\raggedright
\bibitem{BE}
R.~Bieri and B.~Eckmann,
\DOI{10.1007/BF01404060}{Groups with homological duality generalizing
Poincar\'e duality},
\emph{Invent. Math.} \textbf{20} (1973), 103--124.

\bibitem{BH}
M.~R.~Bridson and A.~Haefliger,
\emph{Metric Spaces of Non-Positive Curvature},
Grundlehren der mathematischen Wissenschaften, vol.~319,
Springer-Verlag, Berlin, 1999.

\bibitem{Br}
K.~S.~Brown,
\DOI{10.1007/978-1-4684-9327-6}{\emph{Cohomology of Groups}},
Graduate Texts in Mathematics, vol.~87,
Springer-Verlag, New York, 1982.

\bibitem{Charney}
R.~Charney,
An introduction to right-angled Artin groups,
\emph{Geom. Dedicata} \textbf{125} (2007), 141--158.

\bibitem{Davis}
M.~W.~Davis,
\emph{The Geometry and Topology of Coxeter Groups},
London Mathematical Society Monographs Series, vol.~32,
Princeton University Press, Princeton, NJ, 2008.

\bibitem{FIK}
S.~P.~Fisher, G.~Italiano and D.~Kielak,
Virtual fibring of Poincar\'e-duality groups,
\arx{2506.14666v1} (2025).

\bibitem{Fow}
J.~Fowler,
\DOI{10.1215/ijm/1385129948}{Finiteness properties for some rational
Poincar\'e duality groups},
\emph{Illinois J. Math.} \textbf{56} (2012), no.~2, 281--299.
We use the numbering of \arx{1204.4667v1}.

\bibitem{GS}
R.~E.~Gompf and A.~I.~Stipsicz,
\emph{4-Manifolds and Kirby Calculus},
Graduate Studies in Mathematics, vol.~20,
American Mathematical Society, Providence, RI, 1999.

\bibitem{Green}
E.~R.~Green,
\emph{Graph Products of Groups},
Ph.D. thesis, University of Leeds, 1990.

\bibitem{KN}
E.~I.~Khukhro and V.~D.~Mazurov (eds.),
\emph{The Kourovka Notebook. Unsolved Problems in Group Theory},
21st ed., \arx{1401.0300v52}.

\bibitem{Kie}
D.~Kielak,
\DOI{10.1137/25M1804741}{Virtual fibring of manifolds and groups},
in \emph{Proceedings of the International Congress of Mathematicians 2026},
vol.~4, SIAM, 2026, 343--362.
We use the numbering of \arx{2510.01805v2}.

\bibitem{Kro}
R.~Kropholler,
Constructing groups of type $\FP_2$ over fields but not over
the integers, \arx{2102.13509v1} (2021).

\bibitem{Le}
I.~J.~Leary,
\DOI{10.1112/plms.12135}{Uncountably many groups of type $\FP$},
\emph{Proc. Lond. Math. Soc.} (3) \textbf{117} (2018), no.~2,
246--276.
We use the numbering of \arx{1512.06609v4}.

\bibitem{LS}
I.~J.~Leary and M.~Saadeto\u{g}lu,
\DOI{10.4171/GGD/118}{The cohomology of Bestvina--Brady groups},
\emph{Groups Geom. Dyn.} \textbf{5} (2011), no.~1, 121--138.

\bibitem{LW}
K.~Liu and A.~Wang,
Integral Poincar\'e duality and change of coefficients for groups,
companion manuscript, revision of version~8, 2 January 2027.

\bibitem{Needham}
A.~Needham, Residual finiteness of graph wreath products,
\arx{2509.11170v1} (2025).
\end{thebibliography}
\end{document}